\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
 urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}

\numberwithin{equation}{section}
\newtheorem{introtheorem}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\NS}{\mathrm{NS}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\val}{\operatorname{ord}_3}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Hdg}{\operatorname{Hdg}}
\newcommand{\prooflink}[1]{\unskip\nobreak\hfill\penalty50\hbox{}\nobreak\hfill\mbox{\textup{\hyperref[#1]{Proof in \S\ref*{#1}.}}}\parfillskip=0pt\finalhyphendemerits=0\par}
\newcommand{\SL}{\operatorname{SL}}

\newcommand{\R}{\mathbb R}
\newcommand{\End}{\operatorname{End}}
\newcommand{\ch}{\operatorname{Hom}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\vp}{v_p}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Integral multipliers and exact return]{Integral multipliers and exact return on Albanese powers, permutation lattices and matrix algebras}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={Integral multipliers and exact return on Albanese powers, permutation lattices and matrix algebras}}
\begin{document}
\begin{abstract}
For the normalization of a specific double cover of a nodal surface, we compute the least multiplier for an algebraic section of Albanese restriction in each degree on every power. It equals $3^{\lceil d/2\rceil}$, where $d$ is the maximal number of middle factors in that degree. Opposite congruences give the lower bound and the square of a cross divisor lifts a pair of middle factors. The construction leads to a question about extracting scalars from integral tensors while returning an auxiliary state. We bound the cost by local asymptotic valuations and realize arbitrary slope denominators in Hodge rank five. For a unital algebra the scalar ideal is constant on tensor powers, yet the unit admits exact return at cost zero. We compute minimum auxiliary ranks for transitive permutation lattices of nilpotent groups and for tensor products of matrix algebras with independent special linear symmetries. The proofs use simultaneous bounds for denominators of group averages and a weighted support estimate. Applications include integral Hodge and Galois lattices of elliptic curves and a rank jump at two under full symplectic symmetry.
\end{abstract}
\maketitle
\begingroup\small\tableofcontents\endgroup
\section{Introduction}
Suppose that a map of lattices has a section after passage to the fraction field. What multiplier makes the section integral? If a scalar is extracted using an auxiliary lattice, how small can the lattice be when a chosen state must be restored? The second question already occurs in the first. For a quotient onto a line, a section with multiplier $m$ is a vector mapping to $m$ times a generator. Evaluation against this vector extracts $m$ from the dual map. In several variables the permitted evaluations can be local to the tensor factors, while the auxiliary state can be shared.

An Albanese restriction isolates a nonsplit quotient for which pairing two copies saves one power of three. Permutation and endomorphism lattices give a different extremal case. Their distinguished vectors are algebra units, so all positive powers have the same scalar ideal. Unit extraction is then possible through return if the auxiliary has enough room. We determine the relevant ranks by two estimates, one for averaging projectors and one for the dimensions of simple constituents.

\subsection*{Conventions and main results}
Our notation is local to each of the three settings. We distinguish the following sizes throughout.
\begin{center}
\begin{tabular}{@{}p{.28\linewidth}p{.66\linewidth}@{}}
\toprule
Quantity & Meaning\\\midrule
Tensor rank of $c$ & Least length of a sum of pure tensors over the fraction field.\\
Flattening rank at $i$ & Dimension of the span of contractions of $c$ against all dual vectors at the other sites.\\
Auxiliary rank & Rank of the entire free module on which a return is defined, even if only one state must be returned.\\
\bottomrule
\end{tabular}
\end{center}
A primitive vector belongs to a basis of the underlying free module. At a prime $p$, $v_p$ denotes the valuation with $v_p(p)=1$ and $v_p(0)=+\infty$. A cost is the valuation of a nonzero scalar. For a full return we require the scalar action on every vector, as specified below.

A cycle lifting the identity on one surface gives a lift on a product by exterior multiplication. The resulting multiplier can greatly exceed the minimum. We answer the question on powers posed at the end of \cite{base} by computing the precise saving for its Albanese surface. The construction uses the divisor lattice at the prime three. It also gives a local conversion problem in the setting of categorical arithmetic tensor geometry \cite{catg}, in which forgetting the Hodge structure changes the optimal scalar.

\subsection{The surface and the section problem}
In the surface calculation the varieties are complex and projective. In homogeneous coordinates $a,b,c,d,e$ on $\mathbb P^4$ put
\[
 Q_0=ae+bd+c^2,\qquad
 G=-\tfrac43 bde^2-\tfrac13c^2e^2+2cd^2e+d^4,
 \qquad H=ab^3-3a^2bc-3a^3d .
\]
Let $S$ be the normalization of $V(Q_0,G+H)$ in the extension obtained by adjoining $\sqrt{G/e^4}$. Let $u:S\to J=\operatorname{Alb}(S)$ be the Albanese map based over the $e$-axis. We use the geometric and lattice calculations of \cite[\S\S4--6]{base}. The same equations occur in the supersingular specialization argument of \cite[\S10.1]{cyclo}. The model itself is prior work. In particular $S$ is smooth, $J$ has dimension four, and the Betti cohomology of $S$ is torsion-free. The map $u^*$ is surjective in every degree by \cite[Theorem~5.2]{base}.

In this calculation $b\ge1$ denotes the number of factors. Write $u^b:S^b\to J^b$ for the product map and $H^k(V)=H^k(V,\Z)$. A cycle $Z\in\CH^{2b}(S^b\times J^b)$ acts from left to right by cup product with its class and integration along $S^b$. Define
\[
 I_{b,k}=\{m\in\Z:(u^b)^*Z_*=m\,\id\text{ on } H^k(S^b)\text{ for some }Z\}.
\]
Write $I^{\rm H}_{b,k}$ for the corresponding ideal allowing any integral Hodge morphism $H^k(S^b)\to H^k(J^b)$ in place of $Z_*$. A morphism of Hodge lattices is a map of the underlying free modules preserving Hodge types after complexification. In a localization of the integers we impose the same condition on the rational extension.

\subsection{Section multipliers and local slopes}
In the following formula $d_b(k)$ counts the maximum number of degree-two factors in a K\"unneth summand. The earlier bound in \cite[Corollary~6.2]{base} used one factor of three per such position. Its sharpness for $b=1$ is already known there. For $d_b(k)\ge2$ the following exponent is strictly smaller.
\begin{introtheorem}[Optimal multipliers]\label{main}
For the surface $S$ above, every $b\ge1$ and every $0\le k\le4b$, put
\[
 d_b(k)=\min\{b,\lfloor k/2\rfloor,\lfloor(4b-k)/2\rfloor\}.
\]
Then
\[
 I_{b,k}=I^{\rm H}_{b,k}=3^{\ceil{d_b(k)/2}}\Z .
\]
The least positive multiplier for one correspondence acting simultaneously in all degrees is $3^{\ceil{b/2}}$.
\prooflink{powers}
\end{introtheorem}
Requiring the identity on an auxiliary Hodge structure preserves the minimum. A different phenomenon occurs when separate sites exchange information through a state. We formulate both statements over $R=\Z_{(3)}$, the localization with denominators prime to three, and write $v=\val$.

\begin{introtheorem}[An auxiliary identity]\label{obj}
For any nonzero finite free pure Hodge lattice $A$ over $R$, the least valuation of a nonzero scalar $m$ for which
\[
 ( (u^b)^*\otimes\id_A )s=m\,\id_{H^k(S^b)_R\otimes A}
\]
with $s$ a Hodge morphism into $H^k(J^b)_R\otimes A$ equals $\ceil{d_b(k)/2}$. Here $H^k(-)_R=H^k(-)\otimes R$.
\prooflink{powers}
\end{introtheorem}

To formulate the local problem, take the addition $m_J:J^2\to J$ and the class $w=u_*[S]$. Let $L$ be the action of $(u\times u)^*m_J^*w$ on $H^2(S)_R$. Put
\[
 N=H^2(J)_R(1),\quad M=H^2(S)_R(1),\quad r=u^*:N\to M,
 \quad P=\ker(L-9),\quad B=r^{-1}(P).
\]
The Tate twist $(1)$ decreases each Hodge index by one. We will see that $P$ is a free line of type $(0,0)$. Choose the generator $x$ of square four specified in Lemma~\ref{line} and define $\eta\in B^\vee$ by $r(z)=\eta(z)x$ on $B$. The rank of $B$ is seven and $\eta$ is primitive, as follows from surjectivity and Lemma~\ref{line}.

For $s\ge1$ sites and nonnegative integers $n_i$, take $V_i=(B^\vee)^{\otimes n_i}$ and the local input $\eta_i=\eta^{\otimes n_i}$, with zeroth power $1\in R$. The local maps are Hodge morphisms. To extract a scalar $m$ with a returned tensor, take finite free polarizable weight-zero Hodge lattices $A_i$ over $R$ and a nonzero Hodge tensor $c\in\bigotimes_i A_i$ of type $(0,0)$. Polarizability here means polarizability over $\Q$. Require
\begin{equation}\label{return}
 F_i:V_i\otimes A_i\to A_i,\qquad
 \left(\bigotimes_i F_i(\eta_i\otimes -)\right)c=m c .
\end{equation}
The tensor $c$ is returned exactly as a separate factor of the scalar output. Without an auxiliary one uses only maps $V_i\to R$. A partition $\mathcal P$ of the sites restricts $c$ to a product of nonzero Hodge tensors on its blocks.

\begin{introtheorem}[Local scalar extraction]\label{cat}
For the vector $\eta$ above the least valuation of a nonzero output with partition $\mathcal P$ is
\[
 \sum_{D\in\mathcal P}\ceil{\frac{\sum_{i\in D}n_i}{2}} .
\]
In particular the respective minima without an auxiliary and with unrestricted exact return are
\[
 \sum_i\ceil{n_i/2}\qquad\text{and}\qquad\ceil{\frac{\sum_i n_i}{2}}.
\]
In the unrestricted case, whenever the two values differ, the least ordinary tensor rank of a successful auxiliary attaining the smaller value is two. Rank is measured over $\Q$.
\prooflink{catsec}
\end{introtheorem}

The upper construction adapts a direct sum used for majorization by Duan, Feng, Li and Ying \cite[Theorem~1]{dfly} and for stochastic multipartite transformations by Chen, Chitambar, Duan, Ji and Winter \cite[Theorem~10]{chen}. We retain the integral scalar and optimize it. Unlike a neutral diagonal cost over a field, this scalar can detect a nonsplit inclusion of integral Hodge lattices. The graded support criterion of \cite[Theorems~18.1 and 18.3]{catg} concerns graded vector spaces and degree support. Here the underlying vector spaces can already admit unit extraction while the integral Hodge morphisms do not.

A second argument applies to unrelated local vectors and also gives lower bounds for the ranks of their auxiliaries. For a prime $p$ let $y_i$ ($1\le i\le s$) be nonzero Hodge vectors in polarizable weight-zero Hodge lattices over $\Z_{(p)}$. Use \eqref{return} with $V_i$ the given lattice and $\eta_i$ replaced by $y_i$. Define $\lambda_i$ as the infimum over $j\ge1$ of the least $p$-valuation extractable from $y_i^{\otimes j}$ by a single Hodge functional, divided by $j$. Put $\Lambda=\sum_i\lambda_i$.
\begin{introtheorem}[Independent local slopes]\label{general}
With unrestricted exact return as in \eqref{return}, let $a_*$ be the least $p$-valuation of a nonzero scalar extracted from the local inputs $y_i$. Then
\[
             \ceil{\Lambda}\le a_*\le\lfloor\Lambda\rfloor+1 .
\]
If all local infima are attained then $a_*=\ceil{\Lambda}$. Whenever $a_*=\Lambda$, all local slopes are rational and the flattening rank of every optimal auxiliary at site $i$ is at least the reduced denominator of $\lambda_i$.
\prooflink{slope}
\end{introtheorem}

The denominator bound does not reduce to parity. The next construction keeps the dimension of the input fixed and varies its Hodge types. It is independent of the surface.
\begin{introtheorem}[Unbounded exact ranks]\label{allD}
For every prime $p$ and integers $d\ge2$, $a\ge1$ there is a primitive Hodge vector $y$ in a rank-five polarizable weight-zero Hodge lattice over $\Z_{(p)}$ with single-site extraction cost
\[
                 a\bigl(n-\lfloor n/d\rfloor\bigr)
\]
on the $n$-th power. For $a=1$ and one copy at each of $d$ sites, the least returned cost is $d-1$ and the least tensor rank at that cost is $d$.
\prooflink{cm}
\end{introtheorem}
For instance, at $p=d=3$ the costs on the first six powers are $1,2,2,3,4,4$ when $a=1$. The example also distinguishes the tensor rank of a shared state from the rank of an ambient lattice carrying it. We return to the geometry separately in Section~\ref{curve}, where a test on each candidate curve improves the genus obstruction in the presence of symmetries.

\subsection{Permutation inputs and group averages}
We turn from the valuation of a section to the cost of its auxiliary. For a permutation lattice the pointwise product will supply a unit return. A sharp lower bound depends on the following arithmetic of fixed spaces.

Let $G$ be a finite group, $p$ a prime and $A$ a finite free $\Z_p$-module with a $G$-action. On $V=A\otimes_{\Z_p}\Q_p$ write $e_G=|G|^{-1}\sum_{g\in G}g$ for the averaging projector. Two lattices in $V^G$ measure the failure of this projector to be integral. Write $h=\dim_{\Q_p}V^G$. Choose a basis $c_1,\ldots,c_h$ of $A^G$ and integers $t_i\ge0$ by elementary divisors so that
\[
 A^G\ \subseteq\ e_G A=\bigoplus_{i=1}^h p^{-t_i}\Z_p c_i.
\]
The elementary bound $p^{t_i}\mid |G|$ ignores the rank. A counting argument bounds all directions at once.

\subsubsection*{The averaging bound}
The first assertion is independent of tensor restriction and sharp already for sums of transitive permutation modules for cyclic $p$-groups.
\begin{introtheorem}[Denominators of a projector]\label{F}
For every such action,
\[
 \sum_{i=1}^h p^{t_i}\le \rk A.
\]
In particular, if $p^t e_G u$ is a primitive lattice vector for some $u\in A$ and $t\ge0$, then $\rk A\ge p^t$.
\prooflink{den}
\end{introtheorem}

For the application take $R=\Z_p$ or $\Z$, $H\le G$, $d=[G:H]$, $W=R[G/H]$ with basis $w_x$ and $y=\sum_x w_x$. An auxiliary is a nonzero finite free $R$-module $A$ with a $G$-action. A state return of $m\in R\setminus\{0\}$ consists of an equivariant map
\[
 F:W\otimes_R A\longrightarrow A,\qquad F(y\otimes c)=mc
\]
for a primitive $c\in A^G$. Allowing any nonzero invariant gives the same minimum by cancellation of its content. A full return requires $F(y\otimes -)=m\id_A$. We require a nonzero invariant also for full return, although for nilpotent groups its minimum is unchanged if this is dropped. Denote the minimum auxiliary ranks by $\rho_R(m)$ and $\sigma_R(m)$ respectively. These are module ranks, distinct from tensor ranks of states. This is the single-site form of \eqref{return} for equivariant maps, with full return imposing the additional identity requirement.

\begin{introtheorem}[Local return]\label{G}
Put $a=\vp(d)$, $b=\vp(m)$ and $k=\max(0,a-b)$. For all $G,H$ one has
\[
 p^k\le\rho_{\Z_p}(m)\le\sigma_{\Z_p}(m).
\]
For nilpotent $G$ both inequalities are equalities. When $H$ is normal and $G/H$ is cyclic of $p$-power order or elementary abelian of $p$-power order, every optimal state auxiliary, including its marked vector, is an inflated regular module of a quotient of order $p^k$ with the sum of its basis vectors.
\prooflink{local}
\end{introtheorem}

The local ranks combine differently for states and for full return. For an integer $m\ne0$ put $D=d/\gcd(d,m)$ and $D_p=p^{\vp(D)}$.
\begin{introtheorem}[Integral return]\label{H}
For finite nilpotent $G$ and arbitrary $H$,
\[
 \rho_{\Z}(m)=1+\sum_{p\mid D}(D_p-1),\qquad
 \sigma_{\Z}(m)=D.
\]
\prooflink{global}
\end{introtheorem}
For the regular input of a cyclic group of order $30$ a unit state return costs eight. Full return costs thirty. Both values become one over $\Q$.

For general groups we give a decision procedure. The size of the
modulus is independent of the multiplier.

\begin{introtheorem}[Finite determination]\label{I}
A rank $r$ integral return of either kind exists exactly when some
$r$-dimensional rational representation with nonzero invariants
passes \eqref{eq:group}--\eqref{eq:precision} for that kind at every
$p\mid |G|$. Both minima are determined by the finite tests for
$1\le r\le d$. For a local test at $p\mid |G|$ alone, precision
$3v_p(|G|)$ suffices without a prescribed character. With prescribed character and $a=v_p(|G|)$ the sufficient precision is
\[
 N=\max\{3a,2a+1+\lfloor\log_p r\rfloor\}.
\]
\prooflink{finite}
\end{introtheorem}

The difference from the nilpotent case already occurs on the
projective line.
\begin{introtheorem}[A family of exact ranks]\label{J}
Let $G=\operatorname{PSL}_2(\mathbb F_\ell)$ for an odd prime $\ell\ge5$,
and let $H$ be contained in a point stabilizer. If $D>1$ divides
$\ell+1$, then
\[
 \rho_{\Z}(m)=\sigma_{\Z}(m)=\ell+1.
\]
\prooflink{psl}
\end{introtheorem}

\subsection{Matrix inputs and symmetries}

For a single Hodge input the endpoint of Theorem~\ref{general} can be attained by exact return even if every finite power has strictly larger cost per copy. We compute the minimum rank for this phenomenon on the endomorphism units of elliptic curves. The earlier elliptic conversion problem \cite[\S4]{returns} uses rational coefficients, and the reuse bounds there concern ordinary restriction. Here the integral scalar and ambient rank vary together. In this setting $r$ counts matrix factors and $b$ is a valuation budget.

Fix a prime $p$. For Hodge structures use $R=\Z_{(p)}$, the rationals with denominator prime to $p$. A Hodge lattice here is a finite free $R$-module with a polarizable rational pure Hodge structure. Morphisms are integral over $R$ and preserve the rational Hodge structure. The unit $R$ has type $(0,0)$. For an input $y:R\to M$ of weight zero, also write $y$ for its value at one. For $j\ge1$ define the scalar ideal
\[
 J_j(y)=\{f(y^{\otimes j}): f:M^{\otimes j}\to R\text{ is a morphism}\}.
\]
A return of cost $b\ge0$ uses a weight-zero auxiliary $A$, a primitive Hodge class $c:R\to A$ and a morphism
\begin{equation}\label{eq}
 F:M^{\otimes j}\otimes A\longrightarrow A,\qquad
 F(y^{\otimes j}\otimes c)=p^b c.
\end{equation}
The cost is a valuation, so a unit factor can be absorbed in $F$. Any nonzero $c$ can be divided by its content. Let $\rho_j(b)$ be the least $R$-rank of $A$. This measures the dimension available for ambient morphisms. It does not measure tensor rank, nor does \eqref{eq} require the indicated action on all vectors of $A$.

\subsubsection*{Elliptic inputs}
Let $E_1,\ldots,E_r$ be complex elliptic curves, $r\ge1$. Put
\[
 V_i=H^1(E_i,R),\qquad M_i=\End_R(V_i),\qquad
 M=\bigotimes_{i=1}^r M_i,\qquad y=\bigotimes_{i=1}^r\id_{V_i},
\]
with the induced Hodge structures. Composition makes $M$ an algebra object with unit $y$.
\begin{introtheorem}[Sharp Hodge return]\label{K}
If the curves are pairwise nonisogenous and have no complex multiplication, then for every $j\ge1$ one has
\[
 J_j(y)=2^r R,\qquad
 \rho_j(b)=4^{\max(r-b,0)}\quad(p=2).
\]
For odd $p$ all minima are one. At two, every minimum auxiliary is rationally isomorphic as a Hodge structure to the tensor of the $M_i$ on some $\max(r-b,0)$ factors. The minimum is unchanged if one requires the exhibited input, auxiliary, class and operations to be realized by algebraic correspondences on products of the curves.
\prooflink{ec}
\end{introtheorem}

Over a number field $K$, replace $R$ by $\Z_p$ and $V_i$ by $H^1_{\mathrm{\acute et}}(E_{i,\overline K},\Z_p)$. Allow finite free continuous Galois lattices as auxiliaries, Galois-invariant classes and equivariant maps.
\begin{introtheorem}[Galois return]\label{L}
If the elliptic curves over $K$ are pairwise nonisogenous over $\overline K$ and have no complex multiplication over $\overline K$, the rational classification of Theorem~\ref{K} holds over $\Q_p$. The constructions are defined over $K$, and for every $j\ge1$,
\[
 J_j(y)=2^r\Z_p,\qquad \rho_j(b)=
 \begin{cases}4^{\max(r-b,0)}& p=2,\\1&p\ne2.\end{cases}
\]
\prooflink{ec}
\end{introtheorem}

We isolate the symmetry used in both arguments. Take a discrete valuation ring $R$ with uniformizer $p$ and characteristic-zero fraction field $L$. Let $V_i$ be free of ranks $n_i\ge2$. Write $[r]=\{1,\ldots,r\}$, $d_i=v_p(n_i)$, $n_S=\prod_{i\in S}n_i$ and $d(S)=\sum_{i\in S} d_i$ for $S\subseteq[r]$, using the empty product one. Use $M_i,M,y$ as above. In the following statement a group acts on the $V_i$ and on any auxiliary, with diagonal action on tensors. The joint Zariski closure on the $V_i\otimes L$ is required to contain $\prod_i\SL(V_i\otimes L)$. Return means equivariant return with fixed $c$.
\begin{introtheorem}[Weighted minimum]\label{M}
Under this hypothesis for all $j\ge1$,
\[
 J_j(y)=n_{[r]}R,\qquad
 \rho_j(b)=\min_{\substack{S\subseteq[r]\\d(S)\le b}} n_{[r]\setminus S}^{\,2}.
\]
At equality there is a minimizing $S$ for which $A\otimes L$ is isomorphic to $(\bigotimes_{i\notin S} M_i)\otimes L$ as a representation. The isomorphism can be chosen to carry the remaining unit to $c$.
\prooflink{matrix}
\end{introtheorem}

For equal $n_i=p$ each unit of saving requires a factor $p^2$ in rank. In heterogeneous sizes it is the product of the retained dimensions that must be minimized. For example, at two with sizes $6,4$ and budget one the minimum is $16$, since only the first trace is affordable. At budget two the same choice still wins over tracing the second factor.

A different phenomenon occurs when two curves are isogenous. Their rational groups are linked, but an isogeny need not identify the integral lattices at $p$. Here and below CM means complex multiplication. In a block of isogenous non-CM curves we identify their rational first cohomologies by isogenies, defined over $K$ in the Galois case. Call two lattices equivalent if they differ by a nonzero scalar in this common rational space. The definition is independent of the isogenies since the curves have no complex multiplication. In the Hodge case we localize at $p$ as above.

\begin{introtheorem}[Two lattice classes per block]\label{N}
Suppose there are $t$ blocks with pairwise geometrically nonisogenous non-CM representatives. Within each block assume the identifying isogenies are defined over the base field and there are $e_i\in\{1,2\}$ distinct lattice classes. Use the tensor of the endomorphism units of all curves. In both realizations, at $p=2$ and every $j\ge1$,
\[
      J_j(y)=2^{\sum_i e_i}R,\qquad
      \rho_j(b)=\min_{\substack{S\subseteq[t]\\\sum_{i\in S}e_i\le b}}
                     4^{\,t-|S|}.
\]
At odd primes $J_j(y)=R$ and $\rho_j(b)=1$. The upper bounds admit algebraic realizations.
\prooflink{pairs}
\end{introtheorem}
For example, two distinct lattice classes in one block require two factors of two for scalar extraction. An auxiliary of rank four removes both factors simultaneously. Two independent elliptic curves instead require rank sixteen for a unit return.

The symmetry hypothesis can also be changed. Take a single free lattice $V$ of rank $n=2g$ with a perfect alternating form, and let the acting group preserve the form up to similitude. Suppose its rational closure contains the full symplectic group. In the Hodge setting this means the Hodge group contains the symplectic group, equivalently here one can use the derived group of the Mumford--Tate group when that derived group is symplectic. Put $M=\End_R(V)$ and $y=I_n$.
\begin{introtheorem}[Full symplectic symmetry]\label{O}
For $j\ge1$ one has $J_j(y)=nR$. With $d=v_p(n)$,
\[
 \rho_j(b)=
 \begin{cases}
  1 & b\ge d,\\
  n^2 & p=2,\ b=0,\\
  \binom{n}{2} & b<d\text{ in all other cases}.
 \end{cases}
\]
\prooflink{symp}
\end{introtheorem}
This applies, for instance, to first cohomology of a polarized abelian variety whose polarization is perfect at $p$ and whose rational symmetry has the indicated size. The theorem concerns morphisms of the realizations. No algebraicity assertion for arbitrary abelian varieties is required.

\section{Proof strategy and dependencies}
\subsection{The surface obstruction and local slopes}

The single-copy calculation isolates the unique line requiring a multiplier. A congruence in its preimage gives the lower bound, while a divisor on the square supplies the matching lift. The same pair of facts will then be used at arbitrarily many tensor sites.
\begin{center}
\begin{tikzpicture}[node distance=7mm and 6mm, every node/.style={font=\small,align=center},
 a/.style={draw,rounded corners,text width=40mm,minimum height=10mm,inner sep=2pt},
 e/.style={a,draw=citeblue,dashed}, h/.style={a,very thick,fill=black!6},
 l/.style={-Stealth}]
\node[e] (ge) {Albanese data and section away from 3 \\ \cite[\S\S4--6]{base}};
\node[a,below=of ge] (line) {Line and kernel \\ Lemma~\ref{line}};
\node[a,left=of line] (par) {Parity lemma \\ Lemma~\ref{parity}};
\node[e,right=of line] (div) {Lefschetz $(1,1)$ and \\ cross form \cite[\S7]{base}};
\node[a,below=of par] (low) {Tensor obstruction \\ Corollary~\ref{lower}};
\node[a,below=of div] (pair) {Paired lift \\ Lemma~\ref{pair}};
\node[a,below=of line] (ex) {Exact extraction \\ Proposition~\ref{extract}};
\node[h,below=of low] (main) {Theorem~\ref{main} \\ powers};
\node[h,below=of pair] (ct) {Theorem~\ref{cat} \\ local maps};
\node[h,below=of main] (aux) {Theorem~\ref{obj} \\ trace};
\node[a,right=of aux] (def) {Corollary~\ref{defect} \\ transfer};
\node[e,below=of ct] (sum) {Direct sums \\ \cite{dfly,chen}};
\foreach \i/\j in {ge/line,line/low,par/low,line/pair,div/pair,low/ex,pair/ex,line/ex,ex/main,ex/ct,main/aux,main/def,sum/ct}
 \draw[l] (\i)--(\j);
\node[h,below=of sum] (thd) {Theorem~\ref{general} \\ local slopes};
\node[a,below=of def] (pole) {Trace series and \\ local eigenvalues};
\draw[l] (sum)--(thd);
\draw[l] (pole)--(thd);
\node[a,below=of pole] (cmc) {Split CM weights \\ and specialization};
\node[h,below=of thd] (the) {Theorem~\ref{allD} \\ arbitrary denominator};
\draw[l] (thd)--(the);
\draw[l] (cmc)--(the);
\end{tikzpicture}
\end{center}
Dashed boxes indicate external inputs or precedents and heavy boxes indicate the main results. The geometric data of \cite{base} enter Theorems~\ref{main}--\ref{cat}. We do not assume the existence of the missing curve in \cite[Theorem~7.1]{base}.

The denominator argument in Theorem~\ref{general} uses a trace series independent of the surface. Its application to Theorem~\ref{allD} gives Corollary~\ref{period}. The curve test is separate. The local order in \cite[\S7]{base} gives Proposition~\ref{alternating}, which implies Corollary~\ref{involution}.

\subsection{Group averages and permutation lattices}

For a finite $p$-group, several copies of a $p$-adic representation admit a common rational form. Independent fixed directions then give independent finite differences. Next a local map gives a relative trace. Finally we separate the rational subspaces visible at distinct primes and glue the matching lifts along the augmentation.
\begin{center}
\begin{tikzpicture}[font=\small, box/.style={draw,rounded corners,align=center,minimum width=40mm,minimum height=10mm}, ext/.style={box,dashed,draw=citeblue},arr/.style={-{Stealth},thin}]
\node[box] (a) at (-2.65,0) {Rational form\\Lemma~\ref{poly}};
\node[ext] (b) at (2.65,0) {Bernstein--McMullen\\polynomiality};
\node[box,very thick,fill=black!5] (c) at (0,-1.65) {Theorem~\ref{F}\\and its refinements};
\node[box] (d) at (-4.75,-3.35) {Trace \eqref{trace}\\and coset maps};
\node[box,very thick,fill=black!5] (e) at (0,-3.35) {Theorem~\ref{G}\\local minima};
\node[box] (f) at (4.75,-3.35) {Character support\\and blocking sets};
\node[box] (g) at (-4.75,-5.02) {Common augmentation\\and trace divisibility};
\node[box,very thick,fill=black!5] (h) at (0,-5.02) {Theorem~\ref{H}\\integral minima};
\foreach \x/\y in {a/c,b/c,c/e,d/e,f/e,g/h,e/h}\draw[arr] (\x)--(\y);
\node[box] (l) at (-4.75,-6.74) {Modular correction\\Lemma~\ref{lift}};
\node[box,very thick,fill=black!5] (v) at (0,-6.74) {Theorem~\ref{I}\\finite test};
\node[box,very thick,fill=black!5] (z) at (4.75,-6.74) {Theorem~\ref{J}\\Prop.~\ref{normalgen}};
\draw[arr] (l)--(v);
\draw[arr] (d.west) -- ++(-.32,0) -- ++(0,-4.2) -| (z.south);
\draw[arr] ($(l.west)+(-.32,0)$) -- (l.west);
\end{tikzpicture}
\end{center}
Shading marks the main statements. The dashed node is the external polynomiality theorem. We prove the finite incidence assertion used for the equality case separately. Theorems~\ref{I} and~\ref{J} start directly from relative traces. The former lifts modular actions, while the latter uses a cyclic subgroup to force a rational dimension bound.

The polynomiality input is \cite[Theorem~2.1]{mixed}. The orbit count in Lemma~\ref{poly} controls Theorem~\ref{F}. Its equality case gives Proposition~\ref{cyc}, while Corollary~\ref{read} uses the bound on the largest denominator. Formula~\eqref{trace} also gives Proposition~\ref{fit} via the relative projectivity criterion of \cite{Higman}. The finite projective geometry input in Theorem~\ref{G} is proved here following the incidence principle of \cite{BB}. Theorem~\ref{J} uses Proposition~\ref{normalgen}.

\subsection{Symmetry and auxiliary rank}

The main point is to test the morphism obtained by inserting $c$. Its rational kernel is constrained by symmetry, while its values on integral diagonal matrices are constrained by divisibility. A polynomial on a Boolean cube relates the two constraints.
\begin{center}
\begin{tikzpicture}[font=\small,b/.style={draw,rounded corners,minimum height=10mm,minimum width=40mm,align=center},ext/.style={b,dashed,draw=citeblue}]
\node[b] (a) at (-2.7,0) {Matrix units\\and partial traces};
\node[b] (b) at (2.7,0) {Simple summands\\and Boolean evaluation};
\node[b,very thick,fill=black!5] (c) at (0,-1.6) {Theorem~\ref{M}\\sharp minimum};
\node[ext] (d) at (-4.75,-1.6) {Imai\\Hodge group};
\node[ext] (e) at (4.75,-1.6) {Serre and Lombardo\\open image};
\node[b,very thick,fill=black!5] (f) at (-2.7,-3.2) {Theorem~\ref{K}\\Hodge lattices};
\node[b,very thick,fill=black!5] (g) at (2.7,-3.2) {Theorem~\ref{L}\\Galois lattices};
\node[b] (h) at (0,-4.8) {Correspondences\\and optimal ranks};
\node[b,very thick,fill=black!5] (i) at (-2.7,-6.4) {Lemma~\ref{block}\\Theorem~\ref{N}};
\node[b,very thick,fill=black!5] (j) at (2.7,-6.4) {Symplectic action\\Theorem~\ref{O}};
\foreach \x/\z in {a/c,b/c,c/f,c/g,d/f,e/g,f/h,g/h,h/i}\draw[-{Stealth}] (\x)--(\z);
\draw[-{Stealth}] (b.east) -- ++(2.5,0) |- (j.east);
\end{tikzpicture}
\end{center}
The dashed nodes indicate external group computations. The weighted argument only needs the action on the input. This is why an auxiliary from a larger ambient category cannot improve the lower bound.

The Hodge and Galois group inputs are \cite[p.~368]{Imai} and \cite{SerreEC,Lombardo}. Lemma~\ref{block} extends the support argument of Theorem~\ref{M} to repeated constituents. It supplies the rank bound in Theorem~\ref{N}. Theorem~\ref{O} uses classical symplectic dimensions \cite{FH}. Lemma~\ref{algebra} below explains the common reduction to one copy in the permutation and matrix cases.
\section{The exceptional divisor line}\label{single}
In Sections~\ref{single}--\ref{catsec} we resume the notation $R=\Z_{(3)}$ and $r=u^*$ of the surface problem. We first describe the splitting at three needed to reduce a problem on the full cohomology ring to a scalar lifting problem. Write $(\ ,\ )$ for the intersection form on $M$. For the following linear algebra we suppress the Tate twists.

\begin{lem}\label{line}
The operator $L$ is self-adjoint and semisimple with eigenvalues $9,1,4$ of multiplicities $1,15,6$, respectively. The line $P$ admits a generator $x$ with $(x,x)=4$. The orthogonal complement $P^\perp$ admits an algebraic section of $r$ over $R$. The restriction on divisor lattices has image
\[
               3P\oplus(\NS(S)_R\cap P^\perp).
\]
The kernel of $r$ has rank six. Over $\Q$ it has no Hodge classes and its six one-dimensional characters occur in three opposite pairs with independent weights.
\end{lem}

\begin{proof}
We detail the input from \cite[proofs of Theorems~4.5 and 5.2, \S5.2]{base}. After extending scalars to $\Q(\zeta_9)$, choose degree-one eigenvectors $p_i,q_i$ for $1\le i\le4$, of exponents $h_i,-h_i$ modulo nine with $(h_i)=(1,4,7,6)$. Write $d_i=p_iq_i$ for exterior products. The normalization there gives
\[
 \int_J d_1d_2d_3d_4=1/9,\qquad
 w=3\sum_{i<j} d_i d_j+c\,p_1p_2p_3p_4+c'\,q_1q_2q_3q_4,
 \qquad cc'=9.
\]
The normalization uses the degree-three addition isogeny from the product of the threefold and the elliptic factor, with volume $1/3$ on that product. We can rescale $p_1,q_1$ inversely to make $c=c'=3$. This preserves each $d_i$. The last $d_4$ pulls back along that isogeny to the point class on the elliptic factor.

Define the symmetric form $Q(z,z')=\int_J zz'w$ on $N$ and the map $C:N^\vee\to N$ by the $(2,2)$ part of $m_J^*w$, contracting in the first factor. Then $Q=r^t(\ ,\ )r$ and $L$ is induced on $N/\ker r$ by $CQ$. This follows by pairing a pulled-back input with the first factor of the correspondence. In particular $L$ is self-adjoint by symmetry. The map from $M$ to $N$ used before the last restriction is algebraic, given by $(u\times1)^*m_J^*w$. Denote it by $U$, so $L=rU$.

On the four $d_i$, the two matrices $C,Q$ are $3A,A/3$ where $A$ has zero diagonal and all other entries one. Hence $CQ=A^2$ has eigenvalue nine on $X=\sum_i d_i$ and eigenvalue one on the sum-zero subspace. On each pair $p_iq_j,p_jq_i$ with $i<j$, the two matrices are off-diagonal with entries $-3,-1/3$, so the composition is the identity. For each partition $ij|kl$ of the four indices, use the ordered groups
\[
             (p_i p_j,q_k q_l),\qquad (q_i q_j,p_k p_l).
\]
The diagonal blocks vanish. The off-diagonal blocks are $3B_0$ and $B_0/3$, respectively, with
\[
 B_0=\begin{pmatrix}-1&\epsilon\\ \epsilon&-1\end{pmatrix},
 \qquad \epsilon=\operatorname{sgn}(i,j,k,l).
\]
Indeed reordering $p_i p_j q_i q_j$ gives $-d_id_j$ and the all-$p$ or all-$q$ terms acquire the permutation sign. Thus $CQ$ has eigenvalues four and zero on each of the two groups. The zero eigenspaces form $\ker Q=\ker r$ because $r$ is surjective and the pairing on $M$ is perfect. This proves the spectrum.

The fixed elliptic curve $T\subset S$ in \cite[proof of Theorem~4.5]{base} satisfies $r(d_1+d_2+d_3)=[T]+2r d_4$. Indeed the fixed curve maps isomorphically onto the elliptic factor by \cite[Theorem~4.3]{base}, so the degree $n$ in that normalization is one and $\lambda/\Delta=1$ there. Adding $r d_4$ gives $x=rX=[T]+3r d_4$. Here $3d_4$ is integral since it is pulled back from the quotient elliptic curve, of degree three on the elliptic factor. Thus $x$ is integral and has square $12/3=4$. The equality $x=rX$ also identifies $X$ as rational, since restriction is injective on the rational divisor space and its four generators span the $d_i$ over the splitting field. The orthogonal projector $p$ to $P$ is $z\mapsto(x,z)x/4$ and is algebraic over $R$. On $P^\perp$, $L^{-1}=(5-L)/4$. Hence
\[
                  s_0=U(5-L)(1-p)/4
\]
satisfies $rs_0=1-p$. For a divisor in $P^\perp$ the section $s_0$ gives a divisor class by the Lefschetz $(1,1)$ theorem after clearing denominators prime to three. The projector onto $P$ is integral over $R$ and preserves divisor classes. Hence the cokernel on divisors comes entirely from $P$. Its order is three by \cite[Theorem~5.3]{base}, so the image in that line is $3P$.

For the character assertion, count $p_i$ as $e_i$ and $q_i$ as $-e_i$ in $\Z^4/\Z(1,1,1,1)$. Rational Hodge tensors of even total degree are supported on weight zero. Indeed the holomorphic labels are $p_1,p_2,q_3,q_4$. The Hodge difference and its two conjugates obtained by cyclically permuting the first three indices require the four signed counts to coincide. Conversely this condition gives equal Hodge indices. Each kernel line above has weight $\pm(e_i+e_j)$, so representatives of its three pairs are $e_1+e_j$ for $2\le j\le4$. A combination with coefficients $a,b,c$ is zero only if $(a+b+c,a,b,c)$ has equal coordinates, forcing $a=b=c=0$. This proves the assertion for all tensor powers as well.
\end{proof}

\section{Two congruences and a square of a divisor}
The lower bound below uses only a nonsplit lattice and an involution on its rationalization. The involution need not be defined integrally.

\begin{lem}[Opposite congruences]\label{parity}
Let $R'=\Z_{(p)}$ for an odd prime $p$ and let $B'$ be a finite free $R'$-module with a surjection $q:B'\to R'$. Suppose $q(X')=1$ for a rational vector $X'$ with $pX'\in B'$ and $X'\notin B'$. Let $\sigma$ act by $1$ on $\Q X'$ and $-1$ on $\ker q_{\Q}$. For $n\ge1$ and $z\in (B')^{\otimes n}$,
\[
      \sigma^{\otimes n}z=z\quad\Longrightarrow\quad
      q^{\otimes n}(z)\in p^{\ceil{n/2}}R'.
\]
\end{lem}
\begin{proof}
Choose $h\in B'$ with $q(h)=1$. The element $a=p(h-X')$ is primitive in $K=\ker q$, since $a\in pK$ would give $X'\in B'$. Extend it to a basis of $K$ and define a rational form $f$ by $f(X')=0$, $f(a)=p$, and zero on the other basis elements. Thus $f(h)=1$ and $f(K)\subset pR'$. The map $(q,f)$ takes $B'$ into
\[
 L_+=\{(u,v)\in(R')^2:u\equiv v\bmod p\}.
\]
The involution becomes $(u,v)\mapsto(u,-v)$, carrying this lattice to $L_-$ given by $u\equiv -v\bmod p$. The image of $z$ therefore belongs to $L_+^{\otimes n}\cap L_-^{\otimes n}$. The vectors $h_+=(1,1)$ and $h_-=(1,-1)$ are a basis over $R'$ since two is a unit. In this basis $L_+$ is generated by $h_+,ph_-$ and $L_-$ by $ph_+,h_-$. A word with $j$ negative signs in the intersection has coefficient divisible by $p^{\max(j,n-j)}$. Projection to the first coordinate in every slot adds the coefficients, proving the bound.
\end{proof}

Apply this lemma to the line in Lemma~\ref{line}. We write $\Hdg$ for the module of vectors of Hodge type $(0,0)$ in a weight-zero Hodge lattice.
\begin{cor}\label{lower}
For all $n\ge0$,
\[
                   \eta^{\otimes n}\big(\Hdg(B^{\otimes n})\big)
                   \subseteq 3^{\ceil{n/2}}R .
\]
\end{cor}
\begin{proof}
For $n=0$ the map is the identity. Otherwise $B_\Q=\Q X\oplus\ker r_\Q$ by Lemma~\ref{line}, with $\eta(X)=1$. The image on divisors there implies $3X\in B$ and $X\notin B$, since there is a unique rational Hodge lift. The Hodge character test forces equal counts of each opposite pair of kernel weights in every term. Thus the total kernel count is even. The preceding lemma applies to $q=\eta$, a surjection because $r$ is onto.
\end{proof}

We next construct the lift for two copies, retaining the distinction between a class of type $(2,2)$ and a tensor of cohomological bidegree $(2,2)$.
\begin{lem}[A paired algebraic lift]\label{pair}
There exists a cycle class $z\in H^4(J^2)_R$ of bidegree $(2,2)$ lying in $B\otimes B$ after twisting, with
\[
                      (r\otimes r)z=3x\otimes x .
\]
\end{lem}
\begin{proof}
Write $E=H^1(J)_R$ and let $F$ be the alternating form on $E$ defined by
\[
                      F(a,b)=(x,r(a\wedge b)).
\]
In the eigenbasis of Lemma~\ref{line}, its entries on $p_i,q_i$ are one and its other unordered entries vanish. Indeed each $d_i$ pairs with three distinct $d_j$ with entry $1/3$. The basis volume is $1/9$, so the determinant of $F$ in an integral basis has valuation four, by the square of the change-of-basis determinant.

For the local computation complete at three. We recall the first lattice from \cite[Theorem~4.3 and \S7.1]{base}, with $t$ the order-nine automorphism. For $j=3,9$ write $K_j=\Q_3(\zeta_j)$, $O_j=\Z_3[\zeta_j]$, $\pi_j=1-\zeta_j$, and let the bar denote inversion on roots of unity. After rescaling a generator in one summand we have
\[
 E_{\Z_3}=\{(a,b)\in O_9\oplus O_3:a\bmod\pi_9=b\bmod\pi_3\},
 \qquad t=(\zeta_9,\zeta_3).
\]
There is a perfect symmetric $t$-invariant form $G_0$ on this lattice. We include a construction to specify its behavior on the elliptic factor. The trace dual of $O_j$ is $\Phi_j'(\zeta_j)^{-1} O_j$, with $\Phi_j$ the cyclotomic polynomial. For a monic separable polynomial $f$ of degree $d$ with root $\alpha$ generating the field, the trace of $\alpha^i/f'(\alpha)$ equals the leading coefficient of the degree-$<d$ remainder of $T^i$ modulo $f$, by Lagrange interpolation. This gives zero through $d-2$ and one at $d-1$, proving the dual formula by an anti-triangular pairing with unit anti-diagonal.

The derivative valuations in uniformizers $\pi_9,\pi_3$ are respectively $9,1$, by differentiating $(T^9-1)/(T^3-1)$ and $(T^3-1)/(T-1)$. Set
\[
        g_9=(\pi_9\bar\pi_9)^{-5},\qquad
        g_3=(\pi_3\bar\pi_3)^{-1}.
\]
The two symmetric trace forms $\Tr_{K_j/\Q_3}(g_j a\bar b)$ induce nonzero pairings on $O_j/\pi_j$ with values in $3^{-1}\Z_3/\Z_3$. In fact the dual lattice of $O_j$ for this form is exactly $\pi_jO_j$. Choose the sign of the second form to make the induced pairings cancel on the common residue line. Their signed sum $G_0$ is integral on $E_{\Z_3}$. Its determinant has valuation $-2+2=0$ by the index three. Its restriction to the pure elliptic sublattice $0\oplus\pi_3O_3$ has determinant valuation $-1+2=1$.

Set $A=G_0^{-1}F$ in matrix notation. Both forms are invariant under $t$, so $A$ commutes with $t$. The two distinct cyclotomic factors occur once, hence $A$ acts by $(a_9,a_3)\in K_9\oplus K_3$. Skew-adjointness gives $\bar a_j=-a_j$. On the pure elliptic sublattice the determinant of $F$ has valuation two. Indeed $d_4$ is the volume generator on the elliptic projection $O_3$ and $F(d_4)=1$ as a functional on the second exterior power, while $\pi_3 O_3$ has index three. Thus the determinant of $A$ on that rational summand has valuation one. As the total determinant valuation is four and both residue degrees are one,
\[
              v_{\pi_3}(a_3)=1,\qquad v_{\pi_9}(a_9)=3 .
\]
In particular $a_3^2\in\Q_3$ has valuation one, whereas $a_9^2\in 3O_9$. Here $\bar a_3=-a_3$ places its square in $\Q_3$, while $v_{\pi_9}(3)=6$. The trace of $O_9$ is contained in $3\Z_3$, since $\tfrac13 O_9$ is contained in the trace dual computed above. Thus the degree-six summand contributes a multiple of nine to the trace. The other summand contributes $2a_3^2$ of valuation one. Consequently
\[
                        v\big(\Tr(A^2)\big)=1 .
\]

The inverse matrix $D_0=G_0^{-1}$ is a $t$-invariant cross tensor in $E_{\Z_3}^{\otimes2}$. This lattice of invariants is the completion of the cross divisor lattice. Indeed only opposite exponents pair, all such pairs have Hodge type $(1,1)$, and invariants commute with flat extension as a kernel. Lefschetz's theorem on $(1,1)$ classes gives a cross divisor $D$ lifting $D_0$ modulo nine. In an integral basis $e_i$ identify $D$ with the matrix of $\sum D_{ij} e_i\otimes e_j$.
The contraction of $D^2$ with $F\otimes F$ is
\[
  -\sum_{i,j,k,l}D_{ij}D_{kl} F_{ik}F_{jl}
  \equiv \Tr(A^2)\pmod9 .
\]
The minus sign interchanges two degree-one inputs. For the congruence, use $D_0^t=D_0$ and $F^t=-F$ to write the negative contraction as $\Tr(D_0 F D_0 F)$. Thus the projection of $(r\otimes r)D^2$ onto $P\otimes P$ has coefficient of valuation exactly one, since the normalization divides by $4^2$.

Finally the operator $e_B=1-s_0r$ on $N$ is induced in degree two by algebraic correspondences with coefficients in $R$, and $r e_B=pr$. The maps used preserve cohomological degree, so applying $e_B\otimes e_B$ to $D^2$ keeps its bidegree and gives an algebraic class in $B\otimes B$. Scaling by a unit of $R$ yields the required class.
\end{proof}

The paired class and the one-copy divisor determine all powers of the local scalar ideal.
\begin{prop}\label{extract}
For $n\ge0$ one has
\[
          \eta^{\otimes n}\big(\Hdg(B^{\otimes n})\big)
                 =3^{\ceil{n/2}}R .
\]
The generator is attained by a cycle class on $J^n$ in multidegree $(2,\ldots,2)$.
\end{prop}
\begin{proof}
Use the exterior product of $\lfloor n/2\rfloor$ copies of the paired lift, appending the divisor $3X$ for odd $n$. The empty product has value one. Corollary~\ref{lower} bounds every Hodge input.
\end{proof}

\section{Optimal multipliers and transfer to products}\label{powers}
We separate the lifted complement from the one line that has to be paired. The decomposition respects cohomological degree and uses no projected odd Hodge class on the square.

\begin{proof}[Proof of Theorem~\ref{main}]
At three the degree-zero and degree-four projectors of $S$ are realized by a point and its transpose. For the remaining degrees, $rU$ here denotes the full cohomological action of $(u\times u)^*m_J^*w$. Its eigenvalue on each odd degree is $-4$ by \cite[proof of Theorem~6.1]{base}. Applying $(1-[-1]^*)/2$ to the output of $U$ and dividing by $-4$ gives a section of the odd projector. On degrees zero and four $rU$ is multiplication by eight, giving a section there after composing with the point projectors. Subtraction of these three projectors from the identity isolates degree two. The projector $p$ on that degree is realized by the product $x\times x/4$, so it is zero on the other degrees. Lemma~\ref{line} therefore gives a single algebraic lift of $1-p$ on all cohomology over $R$.

Expand $\id^{\otimes b}$ as a sum of products of $p$ and $1-p$. A term with $j$ factors $p$ is zero in degree $k$ unless
\[
                        2j\le k\le 4b-2j.
\]
For each retained term, lift the $1-p$ factors as above. On the $j$ remaining factors use the product of $j$ copies of $x/4$ on the input and the class of Proposition~\ref{extract} on the output. Its codimension is $2j$ and it lifts $3^{\ceil{j/2}}p^{\otimes j}$. Multiply by the remaining power of three to give the common multiplier $3^{\ceil{d_b(k)/2}}$. Retaining every term gives the simultaneous upper bound. Away from three a section exists by \cite[Corollary~5.5]{base}. Clearing denominators gives two integral multiples, one the claimed multiplier times an integer prime to three, the other a power of three. Their integral linear combinations give the claimed multiplier.

For the lower bound put $d=d_b(k)$. If $k\le2b$, take $d$ positions of degree two, then one of degree one when $k$ is odd, then degree zero elsewhere. For $k>2b$ use the complementary degrees of the analogous choice at $4b-k$. Insert $x$ at each middle position and project the output of a proposed Hodge lift to the same K\"unneth multidegree. This is legitimate for Hodge morphisms by the torsion-free K\"unneth decomposition. Apply $e_B$ in each middle output and restriction in the other positions. In those other positions take the partial trace using evaluation and coevaluation of the corresponding cohomology lattices. The result after the middle twists is a Hodge tensor in $B^{\otimes d}$. Its evaluation by $\eta^{\otimes d}$ is $m$ times a product of ranks equal to one or eight. Indeed $r e_B=pr$, $p(x)=x$, and the composite with restriction before these projections was $m\,\id$. The ranks are units at three, so Corollary~\ref{lower} proves the required divisibility. Taking $k=2b$ proves the simultaneous lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{obj}]
Tensoring a section with the identity gives the upper bound. Conversely iterate the proposed section $j$ times on distinct copies of $H^k(S^b)_R$, using the same $A$ throughout. Each restriction can be moved next to its own section, since it acts only on that output. Restricting all outputs consequently gives $m^j$ times the identity. Trace out $A$ once. Repeat the lower-bound argument above on the chosen multidegree in every group of $b$ copies, obtaining
\[
              jv(m)+v(\operatorname{rank}A)\ge\ceil{j d_b(k)/2}.
\]
Divide by $j$ and let $j$ tend to infinity. Integrality of the valuation gives the claim even when $3$ divides the rank of $A$.
\end{proof}

For products the improved exponent applies to transfer of individual Hodge classes. Write $F^r(V)$ for integral Hodge classes of codimension $r$ modulo integral cycle classes.
\begin{cor}\label{defect}
Let $Y$ be smooth projective of dimension $a$ and take $0\le r\le a+2b$. Then the cokernel of restriction
\[
             F^r(Y\times J^b)\longrightarrow F^r(Y\times S^b)
\]
is annihilated by $3^{\ceil{\min\{b,r,a+2b-r\}/2}}$.
\end{cor}
\begin{proof}
Tensor the preceding construction with the identity of $Y$. A term with $j$ middle lines on $S$ has total degree between $2j$ and $2a+4b-2j$. Thus one retains only $j\le\min\{b,r,a+2b-r\}$. The integral K\"unneth formula has no Tor terms since the surface factors have free cohomology. Hence the operator equality continues to hold even on torsion from $Y$. A cycle correspondence takes Hodge classes to Hodge classes and algebraic classes to algebraic classes. This yields the stated annihilator by passage to the quotient.
\end{proof}

\section{Exact return at several sites}\label{catsec}
The difference between Theorems~\ref{obj} and~\ref{cat} concerns the required output. In \eqref{return} a specified state is preserved, whereas Theorem~\ref{obj} prescribes the action on the entire auxiliary.

\begin{proof}[Proof of Theorem~\ref{cat}]
A Hodge map $V_i\to R$ is an integral Hodge tensor in $B^{\otimes n_i}$. Proposition~\ref{extract} proves the formula without an auxiliary by multiplying its values.

First allow a single auxiliary on all sites and put $N_0=\sum_i n_i$. Since $c$ is a nonzero Hodge tensor in a polarizable weight-zero structure there exists a Hodge functional $\lambda$ over $R$ with $\lambda(c)\ne0$. Indeed use a rational polarization on the tensor product, pair with $c$, and clear denominators. The polarization is definite on real classes of type $(0,0)$ up to the sign convention. Iterate the local maps on $j$ independent copies of the input, always feeding back the previous auxiliary outputs. Insert $c$ once at the beginning and apply $\lambda$ once at the end. Regrouping all sites yields a Hodge functional on $(B^\vee)^{\otimes jN_0}$ with value $m^j\lambda(c)$ at $\eta^{\otimes jN_0}$. Consequently
\[
                   jv(m)+v(\lambda(c))\ge \ceil{jN_0/2}.
\]
The limit gives $v(m)\ge\ceil{N_0/2}$. This argument permits auxiliary tensors with arbitrary denominators prime to three, arbitrary nonzero content, and arbitrary finite local ranks.

For attainment let $a=\ceil{N_0/2}$ and put $A_i=R\oplus V_i$. With $e_i$ the first unit and $z_i$ the second-summand copy of $\eta_i$, choose
\[
                         c=3^a\bigotimes_i e_i+\bigotimes_i z_i.
\]
On $V_i\otimes R$ use the inclusion in the second summand of $A_i$. On $V_i\otimes V_i$ use a functional from Proposition~\ref{extract} with value $3^{n_i}$ and range in the first summand. At one site multiply this second map by $3^{2a-N_0}$, an integral scalar. The first branch of $c$ now gives $3^a\bigotimes_i z_i$ and the second gives $3^{2a}\bigotimes_i e_i$. Their sum is $3^a c$. Both branch maps are Hodge morphisms. This is the integral two-copy specialization of the cyclic direct sum in \cite{dfly,chen}.

If the catalyst factors over a partition, the equality of nonzero pure tensors of block outputs over $\Q$ gives a scalar $m_D$ for every block with $\prod_D m_D=m$. Each $m_D$ lies in $R$: divide the corresponding vector by its content and use a coordinate which is a unit. Applying the preceding argument to each block and multiplying the constructions proves the partition formula.

Finally a rank-one auxiliary over $\Q$ factors into rational Hodge vectors. Indeed each of its factor lines is stable under the Hodge circle by uniqueness of pure tensor factors up to scalars. A rational line in weight zero has type $(0,0)$, since complex conjugation reverses the two indices. Rescale the factors to primitive vectors over $R$ and cancel the overall scalar. The singleton partition then precludes any saving. The displayed two-branch tensor has rank at most two and hence exactly two whenever there is a saving.
\end{proof}

\subsection{Examples and scope}
On $S^2$ one multiplier three suffices even in degree four. The exterior product of two optimal one-copy lifts would have multiplier nine in that degree. On $S^3$ the degree-six multiplier is nine and is unchanged by any auxiliary identity. By contrast, for two local inputs $n_1=n_2=1$, a shared state reduces the extracted scalar from nine to three. The construction works even though a product auxiliary cannot reduce the scalar. At four single-copy sites one can use two disjoint pairs, obtaining the same valuation two as with a single unrestricted auxiliary.

Forgetting Hodge types, each $\eta_i$ is primitive in a free $R$-module and can be sent to one by a linear functional. After tensoring with $\Q$ the corresponding Hodge map exists as well, by the rational lift $X$. Both the integral lattice and the category of allowed maps matter. This example separates the two forgetful operations from the joint requirement. It makes no assertion of logical independence from other presentations of the same category.

\section{Variable inputs and a bound from local eigenvalues}\label{slope}
The argument by contraction in Theorem~\ref{cat} uses a common input. With unrelated inputs, a functional on the entire tensor product could have a smaller valuation than a product of local functionals. A trace taken at each site separately handles this issue.

Fix a prime $p$, put $R_p=\Z_{(p)}$, and use the valuation $v_p$ normalized by $v_p(p)=1$. At site $i$ take a nonzero Hodge vector $y_i$ in a polarizable weight-zero Hodge lattice $W_i$ over $R_p$. Define
\[
 a_i(j)=\min_{f(y_i^{\otimes j})\ne0} v_p\bigl(f(y_i^{\otimes j})\bigr),
 \qquad \lambda_i=\inf_{j\ge1}\frac{a_i(j)}j,
 \qquad \Lambda=\sum_i\lambda_i ,
\]
where the minimum runs over Hodge morphisms $f:W_i^{\otimes j}\to R_p$. Polarization supplies a nonzero value after clearing denominators. Tensoring optimal functionals gives subadditivity, so $a_i(j)/j$ tends to $\lambda_i$. Indeed for fixed $h$ write $j=qh+r$ with $0\le r<h$ and bound $a_i(j)$ by $qa_i(h)+a_i(r)$, setting $a_i(0)=0$.

\begin{proof}[Proof of Theorem~\ref{general}]
For the lower bound consider any solution of \eqref{return} with these inputs. Put $D_i=F_i(y_i\otimes-)$, an endomorphism of the local auxiliary. Its $j$-th power has trace equal to the evaluation of a Hodge functional on $y_i^{\otimes j}$. To obtain the functional compose $j$ copies of $F_i$ along the auxiliary and contract its last output with its first input. In particular
\[
                       v_p(\Tr D_i^j)\ge j\lambda_i ,
\]
including zero traces with valuation infinity. Work in a finite extension of $\Q_p$ splitting every characteristic polynomial. For the distinct nonzero eigenvalues $\alpha$ of $D_i$ let $b_\alpha$ be their multiplicities. The formal identity
\[
 \sum_{j\ge1}\Tr(D_i^j)T^j=
     \sum_\alpha\frac{b_\alpha\alpha T}{1-\alpha T}
\]
shows that $v_p(\alpha)\ge\lambda_i$ for every such eigenvalue. Otherwise multiply by $\prod_\beta(1-\beta T)$ and substitute $T=1/\alpha$. The power series converges since its terms have valuation at least $j(\lambda_i-v_p(\alpha))$. The left side after multiplication vanishes while the right side equals $b_\alpha\prod_{\beta\ne\alpha}(1-\beta/\alpha)\ne0$ in characteristic zero.

Since $m\ne0$ is an eigenvalue of $\bigotimes_i D_i$, triangularizing each $D_i$ writes $m$ as a product of local eigenvalues. This proves $v_p(m)\ge\ceil{\Lambda}$. Moreover if $v_p(m)=\Lambda$, each local eigenvalue used has valuation $\lambda_i$. We may restrict each $D_i$ to the rational support of $c$ at that site, namely the image of contraction with all other dual spaces. Indeed the support of the output is contained in the image of the input support by $D_i$, and equality with $mc$ forces the image to equal the original support by dimension. The eigenvalue bound holds on this invariant subspace as well. If $\lambda_i=u_i/v_i$ in lowest terms, the minimal polynomial over $\Q_p$ of that eigenvalue has degree divisible by $v_i$. Its conjugates have the same valuation, and their product has integer valuation. Consequently the flattening rank of $c$ there is at least $v_i$.

For the upper bound, let $h\ge1$ and $a$ be an integer with $ha\ge\sum_i a_i(h)$. Put $A_i=\bigoplus_{j=0}^{h-1}W_i^{\otimes j}$. Use the nonzero Hodge tensor
\[
                  c=\sum_{j=0}^{h-1}p^{(h-1-j)a}
                              \bigotimes_i y_i^{\otimes j}
                 \quad\text{in }\bigotimes_i A_i .
\]
At each site concatenate one input until reaching length $h$. At that step apply an optimal functional, scaled by a unit to give $p^{a_i(h)}$, and return to the zeroth summand. At one site multiply that last map by $p^{ha-\sum_i a_i(h)}$. Each positive-length term now has $p^a$ times its original coefficient, and the zeroth term has coefficient $p^{ha}$, as required. This gives rank at most $h$. If $a>\Lambda$, a sufficiently large $h$ works by convergence. If every infimum is attained, take a common multiple of the attaining indices. Subadditivity and the lower bound from the infimum imply $a_i(h)=h\lambda_i$ for each $i$, so $a=\ceil{\Lambda}$ works. This proves Theorem~\ref{general}.
\end{proof}

For $y_i=\eta_i$ the local slope is $n_i/2$, attained at two by Proposition~\ref{extract}. When the sum of the multiplicities is even, every optimal returned state must therefore have flattening rank at least two at each site of odd multiplicity. The rank-two construction attains these local lower bounds simultaneously.

\section{Arbitrary denominators in fixed rank}\label{cm}
We construct a quotient to the trivial Hodge line. The two weights seen by a particular functional force its evaluation to be a polynomial of small degree. The integral lattice then forces divisibility of all the coefficients. We use two conjugate pairs to keep the construction rational.

\subsection{A lattice at a split prime}
Fix $p,d,a$ as in Theorem~\ref{allD}. Put $P_0=p^a$ and $K=\Q(\sqrt{1-4p})$. The polynomial $T^2-T+p$ has distinct roots modulo $p$, including at two. Thus $K$ is imaginary quadratic and split at $p$. For $u>0$ let $U_u$ be the rational space $K$ with the two embeddings of types $(u,-u)$ and $(-u,u)$, using the same ordering of the embeddings throughout. This is polarizable: the form $(-1)^u\Tr_{K/\Q}(x\bar y)$ pairs opposite types, and the Weil operator multiplies by $(-1)^u$. Adjoin a trivial line with generator $X_0$ and take
\[
                    B_0=\Q X_0\oplus U_1\oplus U_{d-1}.
\]
Even at $d=2$ these are separate summands. The rational projection $q$ to the first coordinate is a Hodge morphism.

Choose an embedding of $K$ into $\Q_p$. In the split basis let $e$ have index $+1$ in the first pair and $f$ index $-(d-1)$ in the second. Denote their opposite coordinates by $e',f'$. These indices refer to the first Hodge index over the splitting field. In $B_0\otimes\Q_p$ take the lattice $L$ with basis
\[
            h=X_0+e/P_0,\qquad e,\qquad v=(f-e)/P_0,\qquad e',\qquad f'.
\]
Use $B_p=B_0\cap L$ over $\Z_{(p)}$. To see that this has completion $L$, sandwich $L$ between two powers of $p$ times the completion of a rational coordinate lattice. The same inclusions after intersection give freeness of full rank. Density of $B_0$ in its completion gives density of $B_0\cap L$ in the open lattice $L$. In particular $q$ is integral and primitive, since $q(h)=1$. We use $y=q$ in $B_p^\vee$.

On tensor powers the rational Hodge subspace after scalar extension to $\Q_p$ is precisely the span of the words of total index zero. Indeed over $K$ the embedding lines are defined and conjugation negates all indices. The projection onto the words of total index zero thus descends to $\Q$, and over $\C$ its image is the whole $(0,0)$ space. Integral Hodge tensors are the intersection with this rational image. Clearing denominators in linear equations for the image and using flatness of completion shows that their completion is the corresponding intersection in $L^{\otimes n}$. Evaluation of $q^{\otimes n}$ commutes with this base change. We may therefore compute the ideal in $\Z_p$, since completion detects the exponent of an ideal of $\Z_{(p)}$.

\subsection{A degree bound and a matching tensor}
\begin{proof}[Proof of Theorem~\ref{allD}]
Let $z$ be an integral tensor of total index zero in the completed lattice and put $k=\lfloor n/d\rfloor$. For an indeterminate $T$, define a functional $\ell_T$ by
\[
 \ell_T(X_0)=1,\quad \ell_T(e)=-P_0,\quad
 \ell_T(f)=-P_0+P_0^2 T,\quad \ell_T(e')=\ell_T(f')=0 .
\]
Its values on $h,e,v$ are $0,-P_0,P_0T$, respectively. Consequently
\[
                \ell_T^{\otimes n}(z)\in P_0^n\Z_p[T].
\]
Among the surviving words each occurrence of $f$ requires $d-1$ occurrences of $e$. Hence the polynomial has degree at most $k$. Evaluating at $T=1/P_0$ kills $f$. Every word containing $e$ but no $f$ and neither opposite coordinate has positive index. The value is therefore precisely $q^{\otimes n}(z)$ and belongs to $P_0^{n-k}\Z_p$. This argument needs no division by $d$.

For the reverse inclusion use $P_0 X_0=P_0h-e$ in a single slot. In a block of length $d$ take
\[
 z_d=P_0^{d-1}X_0^{\otimes d}
           -\frac{(-1)^d}{P_0}\,e^{\otimes(d-1)}\otimes f .
\]
Both terms have total index zero. Substitution of $X_0=h-e/P_0$ shows that only the term with $d$ copies of $e$ can have a denominator in the first expansion. It cancels exactly with the corresponding term from $f=e+P_0v$. Thus $z_d$ is integral and has value $P_0^{d-1}$. Tensoring $k$ such blocks and $n-dk$ singles attains the stated exponent. The descent of the evaluation ideal proved above is essential here: the displayed split tensor itself need not be rational.

For $a=1$ the slope is $(d-1)/d$ and is attained at $d$. At $d$ sites the sum is $d-1$. Theorem~\ref{general} forces flattening rank at least $d$ at each site. Every pure-tensor expression bounds each flattening rank from above by its length. The construction in Section~\ref{slope} with $h=d$ has length $d$, proving both minima.
\end{proof}

Here the size of the Hodge indices grows with $d$. The construction establishes unboundedness in fixed dimension without asserting unboundedness for fixed Hodge numbers and types.

\begin{cor}\label{period}
Use the preceding vector with $a=1$ at $s$ sites with inputs $y^{\otimes n_i}$, $n_i\ge0$. For any partition of the sites the least valuation is
\[
 \sum_{D\in\mathcal P}
 \left(N_D-\left\lfloor N_D/d\right\rfloor\right),
 \qquad N_D=\sum_{i\in D}n_i .
\]
Without a partition constraint, suppose $d\mid\sum_i n_i$ and put $h_i=d/\gcd(d,n_i)$. Every optimum has flattening rank at least $h_i$ at each site and one optimum attains all these bounds simultaneously. Its tensor rank is at most $\operatorname{lcm}_i h_i$. In particular if some $h_i$ is this common multiple, the minimum tensor rank equals that number.
\end{cor}
\begin{proof}
At site $i$ the slope is $n_i(d-1)/d$ and its least positive attaining index is $h_i$, also when $n_i=0$. Apply Theorem~\ref{general} on each block and the factorization argument of Section~\ref{catsec}. For the rank assertion use the cyclic construction separately at lengths $h_i$. Write $w_{i,j}$ for $y^{\otimes n_i j}$ in summand $j$, $0\le j<h_i$. The local operator shifts these vectors cyclically, multiplying by $p^{h_i n_i(d-1)/d}$ at wraparound. The tensor of these operators on the simultaneous orbit of the zeroth term is a weighted cycle of length $H=\operatorname{lcm}_i h_i$. The product of its edge weights is $p^{H\Lambda}$. Hence it has a rational eigenvector with eigenvalue $p^\Lambda$: start with coefficient one and at each step multiply the coefficient by the edge weight divided by $p^\Lambda$. The final coefficient agrees with the first. Clear denominators to obtain an integral Hodge tensor of rank at most $H$. At site $i$ it is supported on the $h_i$ displayed vectors, and Theorem~\ref{general} forces equality.
\end{proof}

\section{Multiplicity and symmetries of a candidate curve}\label{curve}
We now return to the separate problem of algebraicity on the square of the fourfold $J$. The local criterion in \cite[Corollary~7.2]{base} asks for a curve whose Jacobian admits $J$ as a retract up to a multiplier prime to three. The following calculation determines the largest number of copies split off from an individual candidate. It applies to orthogonal summands as well.

Here a witness means a smooth connected complex projective curve $C$ admitting homomorphisms $J\to\operatorname{Jac}(C)\to J$ whose composite is multiplication by an integer prime to three. Let $E=H^1(J,\Z_{(3)})$. We use the calculation of the Hodge endomorphism order and the perfect form in \cite[\S7]{base}. In that reference a two-by-two skew-adjoint Gram matrix suffices for a particular curve. We use the whole space of maps to obtain a multiplicity for each candidate. In its completed notation the order $\mathcal O$ is commutative local with maximal ideal $\mathfrak m$ and residue field $\mathbb F_3$. The rank-eight lattice $E$ has, after completion, a perfect symmetric Hodge pairing $G_E$ with values in the twist $(-1)$. Its adjoint on $\mathcal O$ induces the identity on the residue field. Here completed Hodge maps mean $\Z_3$-linear combinations of integral Hodge maps, and not arbitrary maps of the underlying completed modules.

For a weight-one Hodge lattice $D$ over $\Z_{(3)}$ with a perfect alternating Hodge pairing $Q_D$ into the same twist, put
\[
 U_D=\operatorname{Hom}_{\Hdg}(E,D)\otimes_{\Z_{(3)}}\Z_3 .
\]
Define $u^\dagger:D\to E$ in the completed category by $G_E(x,u^\dagger z)=Q_D(ux,z)$ and use $[u,v]=u^\dagger v$. This is a skew-Hermitian pairing on the right $\mathcal O$-module $U_D$. Indeed interchanging the variables gives the negative of the adjoint on $\mathcal O$, by symmetry of $G_E$ and alternation of $Q_D$. Reduction gives an alternating form on $U_D/U_D\mathfrak m$.

\begin{prop}\label{alternating}
The rank $r_D$ of this residual form equals the largest $r$ for which $E^{\oplus r}$ splits off $D$ by Hodge maps over $\Z_{(3)}$. It is even and additive on orthogonal sums with perfect restricted pairings.
\end{prop}
\begin{proof}
Lift a basis of a nondegenerate subspace of dimension $r_D$ to maps $u_i$. Their Gram matrix is invertible over the local ring, so multiplying the column of adjoints by its inverse gives a retraction of the map with columns $u_i$. Conversely the entries of any retraction are adjoints of maps $v_j$ by perfectness of the two pairings. The identities $v_j^\dagger u_i=\delta_{ji}$ give a residual submatrix of rank $r$, forcing $r\le r_D$. To descend a splitting from the completion, approximate both maps in the finite modules of Hodge maps by maps over $\Z_{(3)}$ modulo three. Their composite is the identity modulo three, hence has determinant a unit over $\Z_{(3)}$. Its inverse is integral and rationally Hodge. Correct the retraction by this inverse. Evenness follows from alternation in odd characteristic and additivity from the orthogonal decomposition of the Hom modules.
\end{proof}

\begin{cor}\label{involution}
If a smooth connected curve $C$ of genus $g$ witnesses the Jacobian criterion and has an involution with quotient of genus $h$, then
\[
                  \max(h,g-h)\ge8.
\]
In particular a genus-eight witness can have no involution with quotient of positive genus.
\end{cor}
\begin{proof}
A prime-to-three retract is equivalent to a splitting on localized first cohomology, by contravariance and the description of complex abelian varieties by their integral Hodge structures in degree one. In the reverse direction one clears denominators prime to three in both maps. For $D=H^1(C,\Z_{(3)})$ the cup form is perfect. The half-sum and half-difference projectors of an involution are integral and self-adjoint, so their images have perfect pairings. The invariant part has rank $2h$, by pullback and trace for the quotient map, whose two composites are multiplication by two and the sum of the two group elements. These identities follow by pushing forward the pullback of a divisor and pulling back the pushforward, respectively. At ramification points the repeated point contributes twice, as does its stabilizer. The other part has rank $2(g-h)$. A positive residual rank in the sum forces rank at least two on one part by Proposition~\ref{alternating}. That part has rank at least sixteen. A nonidentity involution in genus eight has quotient genus less than eight by Riemann--Hurwitz.
\end{proof}

More generally a candidate is excluded by any orthogonal decomposition over $\Z_{(3)}$ into perfect Hodge summands of ranks less than sixteen. The argument does not construct a candidate passing the test.

\section{When direct extraction misses the limiting cost}\label{mechanism}
The examples in Section~\ref{cm} have a finite power attaining the slope. A different mechanism occurs for a marked unit. We record it for both Hodge and equivariant maps, writing $R$ for the relevant coefficient ring and $J_j$ for the corresponding evaluation ideal.

\begin{lem}[Return of the unit]\label{algebra}
Let $M$ be a nonzero finite free unital associative algebra with multiplication and unit $y$ among the allowed morphisms. Assume that these morphisms are closed under composition and tensor product and include the identity maps. For $j\ge1$,
\[
  J_j(y)=J_1(y).
\]
At any fixed multiplier the same auxiliaries and marked states permit return at all lengths, both for state return and for full return. The auxiliary $M$ itself permits full return of the scalar one. Over a discrete valuation ring, with uniformizer $p$, if $J_1(y)$ is nonzero and proper then the limit of $v_p(J_j(y))/j$ is zero, and the infimum is attained by no direct scalar extraction at finite length.
\end{lem}
\begin{proof}
Insert $j-1$ units to obtain $M\to M^{\otimes j}$ and multiply in order to obtain $M^{\otimes j}\to M$. The two maps carry the specified inputs into each other. Precompose any scalar functional or return map with the appropriate map on its input. The effect on the auxiliary at the marked input is unchanged. Multiplication on $M$ returns every element when the first argument equals $y$. The unit is primitive because a linear functional taking value one at $y$ is obtained by applying left multiplication to a basis vector and reading that vector's coordinate. This functional need only be linear on the underlying module. Finally the valuation of the common ideal is a fixed positive integer, so division by $j$ proves the assertion.
\end{proof}

On $R[G/H]$ we use pointwise multiplication of functions on cosets, so the sum of the basis vectors is the unit and the action preserves multiplication. On $\bigotimes_i\End_R(V_i)$ we use composition in each factor. Neither algebra structure determines the minimum rank by itself. In the first case the averaging operator controls this rank. In the second case a rational kernel and its integral position give the necessary information.
\section{Orbit polytopes and denominators}\label{den}
We now use $G$, $A$, $V$, $e_G$ and $t_i$ as in Theorem~\ref{F}. The following estimate allows vectors which have not been put in elementary divisor form. For a finite $p$-group $P$ acting on $A$ write $h_P=\dim V^P$.
\begin{lem}\label{poly}
Suppose $u_1,\ldots,u_l\in A$ and $s_1,\ldots,s_l\ge0$ satisfy
\[
 w_i=p^{s_i}e_Pu_i\in A,\qquad
 \overline w_1,\ldots,\overline w_l\text{ are independent in }A/pA.
\]
Then $\sum_{i=1}^l(p^{s_i}-1)\le\rk A-h_P$.
\end{lem}
\begin{proof}
Write $r=\rk A$. First, for some $M>0$ the direct sum $V^M$ has a rational form $U$. Indeed every eigenvalue of an element of $P$ is a $|P|$-th root of unity. The local Galois group at $p$ induces all automorphisms of the cyclotomic field of this order, by the Eisenstein criterion for shifted prime-power cyclotomic polynomials. Thus the character of $V$ is rational-valued and its absolutely irreducible multiplicities are constant on Galois orbits. For each orbit, the sum of the corresponding primitive central idempotents is rational. Its ideal in $\Q[P]$ has each constituent $\chi$ of that orbit with multiplicity $\chi(1)$ after splitting. Choose $M$ divisible by all these dimensions and take enough copies of each ideal to get the character of $V^M$. This computation uses ordinary character theory \cite{Serre}. It gives an isomorphism over $\Q_p$ itself. Indeed the space of intertwiners commutes with extending scalars by linear equations, and its determinant polynomial is nonzero at some point over the infinite field $\Q_p$.

Take copies of each $u_i$ supported in individual summands of $A^M$. Index the list by $j=(i,b)$ with $1\le b\le M$. Approximate the copy indexed by $j$ by $v_j\in U$ modulo $p^{1+\vp(|P|)}A^M$, using density in a rational basis. All $v_j$ are integral at $p$ and the vectors $w'_j=p^{s_i}e_P v_j$ are independent modulo $p$ in $A^M$. Put $L=\sum_j\Z[P]v_j$. This is a lattice in its real span inside $U\otimes_\Q\R$, as it is finitely generated in a rational vector space. It also lies in $A^M$ under the chosen $p$-adic identification.

In the real space take $Q_j=\operatorname{conv}(P v_j)$. For nonnegative integers $n_j$, the number
\[
 B(\mathbf n)=\#\bigl(L\cap\textstyle\sum_j n_j Q_j\bigr)
\]
is a polynomial by Bernstein--McMullen \cite[Theorem~2.1]{mixed}. It has total degree at most $M(r-h_P)$. Indeed all differences of vertices lie in $\ker e_P$, of that dimension on $U$. Translate the polytopes individually by $-v_j$ into that kernel. Translation on sums is integral, and the number of lattice points for $\max n_j\le N$ is $O((1+N)^{M(r-h_P)})$ there. A higher nonzero leading part would violate this estimate along some positive integral ray.

On the box $0\le n_{(i,b)}<p^{s_i}$ a fixed lattice point of $P$ must equal
\[
 \sum_{j=(i,b)} n_j e_Pv_j=\sum_{j=(i,b)} n_j p^{-s_i} w'_j .
\]
This follows by applying the projector to the whole sum of polytopes. Independence modulo $p$ makes the $w'_j$ part of a $\Z_p$-basis. Membership in $A^M$ forces all $n_j=0$ in this box. Every nontrivial orbit of a $p$-group has size divisible by $p$. Thus $B$ vanishes modulo $p$ on the box except at zero, where it is one. Apply the forward difference of order $p^{s_i}-1$ in each variable $n_{(i,b)}$ at the origin. The resulting integer is $\pm1$ modulo $p$ by the box computation. Each difference decreases total degree by at least one. Consequently
\[
 M\sum_i(p^{s_i}-1)\le M(r-h_P).
\]
This proves the lemma without assuming a rational form of $V$ itself.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{F}]
Choose $u_i$ with $e_Gu_i=p^{-t_i}c_i$. For a Sylow $p$-subgroup $P$ put $v_i=\sum_{g\in P\backslash G}g u_i$ using one representative per left $P$-orbit in $G$. Then $p^{t_i}e_Pv_i=[G:P]c_i$. These are independent modulo $p$ since $A^G$ is saturated and $[G:P]$ is a unit. Lemma~\ref{poly} gives the claim as $h_P\ge h$. For the last assertion apply the same argument to a single vector with $h_P\ge1$. In a transitive permutation module of degree $p^t$ the projection of a basis vector is the basis sum divided by $p^t$. A cyclic $p$-group of sufficiently large order realizes any finite list by direct sums.
\end{proof}

\subsection{Reading off the denominators from finitely many levels}
For a $G$-lattice $A$ over $\Z_p$ of rank $r>0$, retain its additive group of invariant states. At level $m\ge0$ identify states whose difference pairs into $p^m\Z_p$ with every invariant integral functional. The equivalence relation uses the additive group of states on the given lattice, with no change of the ambient lattice. Let $p^{b_m}$ be the number of classes. In particular $b_0=0$.

\begin{cor}\label{read}
The numbers $b_m$ for $0\le m\le 1+\lfloor\log_p r\rfloor$ determine all the elementary denominators, including their multiplicities. More precisely,
\[
 b_m=\sum_i\max(0,m-t_i),\qquad
 b_{m+1}-b_m=\#\{i:t_i\le m\}.
\]
\end{cor}
\begin{proof}
An invariant functional has the same value on $x$ and $e_G x$, so its restriction to the invariant space lies in the dual lattice of $e_G A$. Every element of that dual gives an invariant functional by precomposing with $e_G$. In the basis $c_i$, the possible values along the $i$th coordinate are therefore independently $p^{t_i}\Z_p$. The level-$m$ kernel consists of vectors with $i$th coordinate divisible by $p^{\max(0,m-t_i)}$. This gives both formulas. Theorem~\ref{F} gives $t_i\le\lfloor\log_p r\rfloor$, including the case of an empty list.
\end{proof}
The rank bound is attained by regular $p$-groups. Counts through level $a$ alone cannot, in general, distinguish the rank $p^a$ regular lattice from a rank $p^a$ lattice with no fixed space when the latter is available. For instance at $p=2$ use the same number of sign characters of a cyclic group of order $2^a$, $a\ge1$, via its quotient of order two. No claim about counting additive states from an unmarked poset is involved.

\subsection{Rigidity of a single extremal direction}
The finite difference proof also constrains the generating vectors. We record this independently of the explicit classifications below.
\begin{prop}\label{cyc}
Let $P$ be a finite $p$-group. If $\rk A=r=p^t$ and $r e_Pu=c$ is primitive in $A$, then $A=\Z_p[P]u$.
\end{prop}
\begin{proof}
Theorem~\ref{F} implies $A^P=\Z_pc$ and $e_P A=\Z_p c/r$. Thus $\lambda:A\to\Z_p$ given by $r e_P x=\lambda(x)c$ satisfies $\lambda(u)=1$. For $r=1$ the assertion follows at once. Otherwise put $B=\ker\lambda$. If the indicated span is proper, the reductions of $gu-u$ do not span $B/pB$. Indeed these differences together with $u$ span $\Z_p[P]u$, and generation modulo $p$ implies generation by Nakayama's lemma.

Repeat the proof of Lemma~\ref{poly} for this single vector with $M$ copies. This time choose a full $P$-stable lattice $L$ in $U$ with $L\otimes\Z_p=A^M$. To construct it, approximate a basis of $A^M$ in $U$ modulo $pA^M$ and take the $\Z[P]$-span. Its closure is $A^M$, so the approximating vectors $v_j$ in the lemma can be chosen in $L$. Translate the polytopes individually by $-v_j$, and set $L_0=L\cap\ker e_P$. Then $L_0\otimes\Z_p=B^M$, by taking the kernel of the integral norm map. Write $L_1$ for the sublattice generated by the differences $g v_j-v_j$. The translated sums have the same counts in $L_0$ as the original sums in $L$, so their mixed difference of order $M(r-1)$ is a unit modulo $p$. Hence $L_1$ has full rank $M(r-1)$ by the degree bound in its real span. If generation failed, the reductions of its generators would lie in a proper subspace of $B^M/pB^M$ by the approximation. Consequently $p\mid[L_0:L_1]$.

Count the translated sums also in $L_1$. Both count polynomials have total degree at most $M(r-1)$. Their top homogeneous parts differ by the factor $[L_0:L_1]$, with the larger count in $L_0$. Indeed on each positive integer ray the leading coefficient is the volume divided by lattice covolume, by the ordinary lattice Riemann sum, and these rays determine a polynomial. The mixed difference of total order $M(r-1)$ kills lower terms. Its value for $L_0$ would therefore be divisible by $p$, since the corresponding difference for $L_1$ is integral. This contradiction proves the proposition.
\end{proof}

\section{Relative traces and the local optimum}\label{local}
For any $H$ write $\End_H(A)$ for its commuting endomorphisms over $R$. Equivariance identifies the possible endomorphisms $F(y\otimes-)$ exactly with
\begin{equation}\label{trace}
 \Tr_H^G(L)=\sum_{gH\in G/H}gLg^{-1},\qquad L\in\End_H(A).
\end{equation}
Indeed take $L=F(w_H\otimes-)$ or define $F(w_{gH}\otimes-)=gLg^{-1}$. For a full return ordinary matrix trace gives $m\rk A=d\operatorname{tr}(L)$. For a state return we only know that $u=Lc\in A^H$ satisfies
\begin{equation}\label{average}
 d e_G u=m c .
\end{equation}
Conversely this suffices whenever an $H$-invariant linear functional $f$ has $f(c)=1$, by setting $L(v)=f(v)u$. For $H=1$ this says exactly that $m$ kills the class of $c$ in the degree-zero Tate group $A^G/(\sum_g g)A$.

\begin{prop}[Unit return on a prescribed lattice]\label{fit}
Over $\Z_p$ a state $c$ admits unit return if and only if it belongs to a $G$-direct summand $B$ of $A$ which is relatively $H$-projective, meaning a summand of $\Z_p[G]\otimes_{\Z_p[H]} B$.
\end{prop}
\begin{proof}
The relative trace criterion of Higman \cite{Higman} in this setting says that $\id_B$ is a relative trace. To see the equivalence, a pair of equivariant maps from $B$ into the induced module and back has the form
\[
 v\longmapsto\sum_{gH}g\otimes L_1(g^{-1}v),\qquad
 g\otimes w\longmapsto gL_2(w),
\]
where $L_i\in\End_H(B)$. The first formula follows from its component at $H$ and the second from the value on $1\otimes B$. Their composite is the trace of $L_2L_1$, and one may take $L_2=\id_B$ for the converse. Extend the trace data by zero on a complement to obtain a return on $A$.

In the other direction divide by the given unit and write $T=\Tr_H^G(L)$ with $Tc=c$. The powers $T^{n!}$ converge $p$-adically to an idempotent $E$. Modulo each $p^j$ the powers in the finite endomorphism monoid are eventually periodic, and sufficiently large factorials are multiples of the period. This proves both convergence and idempotence. The image $B=EA$ contains $c$, and $T|_B$ is invertible since modulo $p$ some positive power on $B/pB$ is the identity. Compress $L$ by $E$ onto $B$ and multiply on the left by $(T|_B)^{-1}$. Its relative trace is $\id_B$, as required.
\end{proof}

We now prove the numerical assertions of Theorem~\ref{G}. For $a>b$, equation~\eqref{average} and Theorem~\ref{F} applied after multiplying $u$ by a unit give the lower bound $p^{a-b}$. For $a\le b$ rank one suffices by scalar multiplication after augmentation. For full return the trace divisibility gives the lower bound even without an invariant. Whenever $H\le K\le G$ with $[G:K]=p^k$, use the basis $z_x$ of $R[G/K]$ and set
\begin{equation}\label{coset}
 F(w_{gH}\otimes z_x)=\mathbf1_{gK=x}z_x.
\end{equation}
This returns $[K:H]\id$ and can be scaled by $m/[K:H]\in\Z_p$. In a finite nilpotent group each subgroup is the product of its Sylow parts, by taking suitable powers of each element. In a finite $p$-group every proper subgroup has larger normalizer, as follows by its action on the set of cosets and counting fixed cosets modulo $p$. Hence one may enlarge a subgroup one factor $p$ at a time by taking an order-$p$ subgroup of the normalizer quotient. This supplies $K$ in the chosen Sylow factor and permits the other factors to be full.

\subsection{Which lattices attain the local minimum?}
For the remaining assertion of Theorem~\ref{G} suppose $H$ is normal and $P=G/H$ is a $p$-group of order $p^a$. Lifting a subgroup of index $p^k$ from $P$ gives the same upper bound even when $G$ itself is not nilpotent. Work first in $A^H$, which contains $c,u$ and is saturated. The rank bound there forces $A^H=A$ in case of equality. If $k=0$, a primitive invariant generates $A$. Assume $k>0$ and absorb a unit in $u$ so that $p^k e_Pu=c$. In particular $p^j e_P$ cannot be integral on $A$ for $j<k$.

If $P$ is cyclic with generator $s$, let $J$ be the set of positive $j$ for which $s$ has an eigenvalue of order $p^j$. The operator $\prod_{j\in J}\Phi_{p^j}(s)$, with $\Phi$ the cyclotomic polynomial, is $p^{|J|}e_P$, by its values on eigenvectors. Thus $|J|\ge k$. Irreducibility of each cyclotomic factor over $\Q_p$ costs $p^{j-1}(p-1)$ dimensions. Including the trivial character, equality at rank $p^k$ forces precisely levels $1,\ldots,k$ with each constituent once. The action factors through the quotient of order $p^k$.

For $P=\mathbb F_p^a$, nontrivial characters occur in orbits indexed by lines in the dual space, via a primitive $p$-th root of unity. Let $\mathcal S$ be the lines present. Each costs at least $p-1$ dimensions. Every codimension-$(k-1)$ subspace of the dual contains one of them. Otherwise the annihilator $B$ of that subspace has order $p^{k-1}$ and the only occurring characters trivial on $B$ are trivial on $P$. Hence $e_B=e_P$, contradicting integrality of $p^{k-1}e_B$.

We give the needed Bose--Burton argument \cite{BB}. A set of lines meeting every subspace of dimension $a-k+1$ has at least $(p^k-1)/(p-1)$ members. For $a=k$ every line is necessary. Otherwise, unless the set is full, project along a missing line. The image has the same meeting property in dimension $a-1$ by taking inverse images, proving the bound by induction. At equality every such projection is injective on the selected lines. A missing line in the span of two selected lines would identify them. Thus the union of selected lines with zero is closed under addition and scaling and is a $k$-space. The rank bound forces equality, so the action factors through the quotient by its annihilator, of order $p^k$.

In either case write $Q$ for the resulting quotient. The map $\Z_p[Q]\to A$ taking $1$ to $u$ sends the basis sum to $c$. Its reduction modulo $p$ is injective. Indeed a nonzero kernel would be a nonzero $\mathbb F_p[Q]$-module with a nonzero fixed vector, by counting orbits on its underlying set modulo $p$. The fixed space of the regular module is the line of the basis sum, whose image is nonzero. Equal ranks now give an integral isomorphism by the determinant criterion. This completes Theorem~\ref{G}.

\section{Gluing different primes}\label{global}
We prove Theorem~\ref{H}. For full return, trace divisibility gives $D\mid\rk A$, and the subgroup construction above supplies $K$ of index $D$ by choosing the Sylow indices independently. Scale \eqref{coset} by $m/(d/D)$. If $D=1$ this also solves the state problem. Suppose $D>1$.

For each $p\mid D$ write $G=P_p\times U_p$ for its Sylow $p$-part and the product of the other parts. In $A\otimes\Z_p$, $e_{U_p}$ is integral. Its image contains $c$ and $e_{U_p}u$, whose $P_p$-average is $(m/d)c$. By Lemma~\ref{poly}, the rational space
\[
 e_{U_p}(A\otimes\Q)\cap\ker e_G
\]
has dimension at least $D_p-1$, since ranks of rational matrices are unchanged over $\Q_p$. These spaces are independent. The product $e_{U_p}e_{U_q}$ is $e_G$ for distinct primes, so applying $e_{U_p}$ isolates its own component. Adding the invariant line gives the required lower bound.

For the lift choose $K_p\ge H$ of index $D_p$. In the permutation lattices $M_p=\Z[G/K_p]$ write $\epsilon_p$ for augmentation, $z_p$ for the basis vector at $K_p$, and $c_p$ for the full basis sum. Take
\[
 A=\{(x_p)\in\bigoplus_{p\mid D}M_p:\ \epsilon_p(x_p)\text{ is independent of }p\}.
\]
Each augmentation is surjective, so this free lattice has rank $1+\sum_{p\mid D}(D_p-1)$. Let $u=(z_p)_p$ and $c=((D/D_p)c_p)_p$. The common augmentations are one and $D$, respectively. At a coordinate attached to $K_p$, the value on $c$ is $D/D_p$. Each prime divisor of $D$ is omitted from at least one of these values. The vector $u$ is $H$-fixed, and the coordinates at $K_p$ are $H$-invariant functionals. Their values on $c$ have gcd one, so an integral combination $f$ has $f(c)=1$. In particular $c$ is primitive. Finally
\[
 \sum_{gH}g u=((d/D_p)c_p)_p=(d/D)c.
\]
Apply \eqref{trace} to $v\mapsto(mD/d)f(v)u$. This realizes $m$ and concludes the proof.

\section{A finite test for arbitrary groups}\label{finite}
The nilpotent formula uses the independence of Sylow factors.
For an arbitrary finite group a candidate auxiliary must have the
same rational representation at every prime. We first give a finite
test at a single prime, then prove that this compatibility suffices.
Classical work of Maranda \cite{Maranda} uses congruences for
equivalence and decomposition of integral representations. Here the
action itself is unknown and must lift together with a vector and
a relative trace constraint. We include the correction argument.

\subsection{Lifting the action and the return}
Fix $p\mid |G|$, put $a=v_p(|G|)$ and let $N\ge3a$. Over
$R_N=\Z/p^N\Z$ seek matrices $R_g$ of size $r$, a column $c$ and
a matrix $L$ of the same size as $R_g$, subject to
\begin{align}
 R_1&=I,\quad R_gR_h=R_{gh},\quad R_gc=c,\quad c\bmod p\ne0,\label{eq:group}\\
 R_hL&=LR_h\quad(h\in H),\qquad
 T=\sum_{gH\in G/H}R_g L R_{g^{-1}}.\label{eq:transfer}
\end{align}
Require $Tc=mc$ for a state or $T=mI$ for full return.
The product identity in \eqref{eq:group} holds for all $g,h\in G$.

\begin{lem}\label{lift}
Solvability over $R_N$ is equivalent to existence of the corresponding
return of rank $r$ over $\Z_p$. The exact action can be chosen to
agree with the tested one modulo $p^{N-a}$.
\end{lem}
\begin{proof}
Reduction proves necessity. Lift the matrices arbitrarily over $\Z_p$,
keeping $R_1=I$. They remain invertible. Suppose their defects
\[
 D(g,h)=R_gR_hR_{gh}^{-1}-I
\]
are divisible by $p^s$, initially $s=N$. In the next display use
$\operatorname{Ad}(R)(A)=RAR^{-1}$. Expanding the product of three
matrices with the two associations gives
\[
 D(g,h)+D(gh,k)
 \equiv\operatorname{Ad}(R_g)D(h,k)+D(g,hk)\pmod {p^{2s}},
\]
since the omitted products have two defects. Put
$b_g=|G|^{-1}\sum_k D(g,k)$, divisible by $p^{s-a}$.
Average the identity in $k$ to obtain
\[
 D(g,h)\equiv b_g+\operatorname{Ad}(R_g)b_h-b_{gh}
                                        \pmod {p^{2s-a}} .
\]
Replacing $R_g$ by $(I-b_g)R_g$ thus gives defects divisible by
$p^{2s-2a}$. Indeed the linear part subtracts exactly the displayed
combination, and every higher term has at least two factors divisible
by $p^{s-a}$. Also $b_1=0$. Iteration sends $s$ to infinity since
$s-2a$ doubles. Completeness gives an exact action $\rho$ congruent
to the original one modulo $p^{N-a}$.

Lift $c,L$ arbitrarily. The equations now hold modulo $p^{N-a}$
with the exact action. Average the column over $G$ and the matrix
under conjugation by $H$. Each change is divisible by $p^{N-2a}$,
as the differences before division are divisible by $p^{N-a}$.
The new $c$ is invariant and primitive, the new $L$ commutes with
$H$, and the return equation holds modulo $p^{N-2a}$, hence modulo
$|G|\Z_p$. Use $T=\Tr_H^G(L)$ with this action. For full return add
$(mI-T)/d$ to $L$. This is integral and commutes with $G$, so its
relative trace corrects the error. For state return write
\[
 w=(mc-Tc)/|G|,\qquad \lambda\in(\Z_p^r)^\vee,\quad \lambda(c)=1.
\]
Here $w$ is integral and invariant. Add to $L$ the sum of the
$H$-conjugates of the map $v\mapsto\lambda(v)w$. Its relative
trace on $c$ is $|G|w$, since every group element occurs once.
This proves sufficiency.
\end{proof}

\subsection{One rational character for all primes}
Now fix a rational representation $V$ of dimension $r$ with
$V^G\ne0$ and character $\chi$. For each $p\mid |G|$ take
\begin{equation}\label{eq:precision}
 N=\max\{3a,\,2a+1+\lfloor\log_p r\rfloor\},\qquad
 \operatorname{tr}(R_g)\equiv\chi(g)\pmod {p^N}\quad(g\in G).
\end{equation}
The trace condition makes sense since the rational character values
are algebraic integers and hence integers.

\begin{proof}[Proof of Theorem~\ref{I}]
A global lattice gives all these solutions by reduction. Conversely,
lift the action at each prime as above. Its character differs from
$\chi$ by values in $p^{N-a}\Z_p$. For every absolutely irreducible
character $\psi$ over $\overline{\Q}_p$ the multiplicity difference
is the sum of those differences times $\psi(g^{-1})$, divided by
$|G|$, by character orthogonality \cite{Serre}. Roots of unity are
integral, so this integer is divisible by $p^{N-2a}>r$. Both
multiplicities lie between zero and $r$, hence they agree. The
isomorphism descends to $\Q_p$: the intertwining equations are linear
over $\Q_p$ and the determinant polynomial on their solution space
is nonzero after extension. Over an infinite field it is nonzero at
some rational point.

Choose $0\ne c_0\in V^G$. We may identify every lifted space with
$V\otimes\Q_p$ taking $c$ to $c_0$, because arbitrary automorphisms
of its invariant part extend by the identity on $\ker e_G$. This
gives local lattices $A_p$ with $c_0$ primitive. At the other primes
use the completions of one global lattice $A_0$ obtained by choosing
a basis starting at $c_0$ in $V^G$ and adjoining the $G$-span of a
basis lattice of $\ker e_G$. There $L=(m/d)I$ suffices.

For clarity choose an integer $b$ supported at the exceptional primes
with $bA_0\otimes\Z_p\subseteq A_p\subseteq b^{-1}A_0\otimes\Z_p$
everywhere. Inside $b^{-1}A_0/bA_0$, take the sum of the designated
local subgroups in its primary decomposition. Its inverse image
is a $G$-stable global lattice with the prescribed completions,
containing $c_0$ primitively. With this lattice and vector fixed,
commutation and return are one integer linear system in the entries
of $L$. It has a solution at every prime. In Smith form each nonzero
diagonal divisibility therefore holds integrally and every zero row
has zero right hand side. This gives a single global $L$.

The simple rational representations occur among the finitely many
simple summands of the regular representation by semisimplicity.
There are only finitely many multiplicity lists of fixed total rank
in this basis. For each list the tests are finite. Rank $d$ suffices
by \eqref{coset} with $K=H$, scaled by $m$. For purely local minima
use Lemma~\ref{lift} with $N=3a$ and omit character conditions. At
primes outside $|G|$ the rank-one solution suffices. This proves all
assertions, without a claim of efficient enumeration.
\end{proof}

\section{Unbounded rank with fixed denominator}\label{psl}
The rational representation needed in the preceding argument can
force a large increase even for denominator two. The next criterion
isolates the two group properties responsible for the exact answer.

\begin{prop}\label{normalgen}
Suppose that $G$ is normally generated by a cyclic subgroup $U$
of prime order $\ell$, and $H\le K\le G$ with $[G:K]=\ell+1$.
If $1<D\mid(\ell+1)$, then
$\rho_{\Z}(m)=\sigma_{\Z}(m)=\ell+1$ with our invariant convention.
\end{prop}
\begin{proof}
Since $d/D=\gcd(d,m)$, the integer $d/(\ell+1)$ divides $m$.
Use \eqref{coset} with the indicated $K$ and scale by $m/[K:H]$.
For the reverse bound take any state return and use
$e_G u=(m/d)c$ from \eqref{average}. For every $p\mid D$ this
vector is nonintegral at $p$, by primitivity. Thus $U$ acts
nontrivially, since otherwise every conjugate would act trivially
and $e_G$ would be the identity. On the rational auxiliary, a
nontrivial constituent for $U$ costs $\ell-1$ dimensions by the
irreducibility of the prime cyclotomic polynomial. The fixed line
costs another dimension. At rank $\ell$ the $U$-fixed space equals
the $G$-fixed space. Consequently $e_U=e_G$: the composite
$e_G e_U$ equals $e_G$ by averaging, and also equals $e_U$ by the
image condition. But $p\ne\ell$, so $e_U$ preserves the local lattice,
a contradiction. Full return includes a primitive invariant here,
hence the state bound applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{J}]
In $\operatorname{PSL}_2(\mathbb F_\ell)$ take the upper unitriangular
subgroup for $U$ and the stabilizer of infinity on the projective
line for $K$. Transitivity gives index $\ell+1$. The conjugates
include the lower unitriangular subgroup. To see generation, write
$x(t),y(t)$ for the upper and lower elementary matrices with
off-diagonal entry $t$. The product $w(t)=x(t)y(-1/t)x(t)$ has
rows $(0,t)$ and $(-1/t,0)$ for $t\ne0$, and $w(t)w(-1)$ gives
$\operatorname{diag}(t,t^{-1})$. Row elimination, using $w(1)$
to exchange the pivot if necessary, therefore generates every
determinant-one matrix. Apply Proposition~\ref{normalgen} after
passing to the quotient by the centre.
\end{proof}

In particular take $H=1$ and $m=|G|/2$. Both ranks tend to infinity
along odd primes, while the nilpotent formula at $D=2$ gives two.
This also shows why the single denominator cannot replace the
character compatibility test in general.

\section{What scalar extension forgets}
The relevance to arithmetic comparison is already visible for Artin representations. For every $j\ge1$ the ideal of values at $y^{\otimes j}$ of equivariant functionals on $W^{\otimes j}$ is $dR$. Indeed diagonal orbits in $(G/H)^j$ map onto $G/H$ with constant fiber size and the constant tuples form one orbit of size $d$. Thus the value ideals have valuation $a=v_p(d)$ after localization at $p$, with limiting cost per copy zero. For $a>0$ no finite power attains this slope.

Compare the marked lattice $(W,y)$ with $(R\oplus\ker\epsilon,(1,0))$, where $\epsilon$ is augmentation. The map $(t,z)\mapsto ty+z$ is an equivariant isomorphism over the fraction field, but extraction on the second marked lattice gives the unit scalar over $R$. Consequently even the marked characteristic-zero representation cannot determine the integral return profile. Cyclic order six occurs already for $\Q(\zeta_7)/\Q$, and the two minimum auxiliary ranks for unit return on its regular integral input are four and six. A comparison formulated after complex scalar extension, such as \cite{ATC}, would require additional lattice data for this question. No assertion from that comparison enters the proofs.

\section{The matrix argument}\label{matrix}
We give the details over $R$ as in Theorem~\ref{M}. They will apply also to Hodge morphisms because taking a kernel or a direct summand can be checked rationally there.

\subsection{Independence of the number of copies}
Apply Lemma~\ref{algebra} to ordered multiplication in the endomorphism algebras. In particular any optimal marked auxiliary at length $j$ works at length one.

The only invariant rational functionals on each matrix factor under conjugation by the special linear group are multiples of trace. Indeed the trace pairing is perfect and the commuting matrices are scalar, by commuting with elementary unipotents. Invariants for a product of groups acting separately on tensor factors are the tensor product of the invariant spaces, by taking invariants one group at a time in a basis of the other factors. Thus any invariant functional on $M$ is a multiple of the product trace. The multiple lies in $R$ by evaluation at the tensor of the first diagonal matrix units. The product trace is available and takes value $n_{[r]}$.

\subsection{Upper bound and a weighted support inequality}
For $S$ with $d(S)\le b$, take $A=\bigotimes_{i\notin S} M_i$ and $c$ its unit. Apply trace to each factor in $S$, multiply the remaining matrices on the left of the auxiliary, and multiply the result by the integral scalar $p^b/n_S$. This realizes \eqref{eq}. We next bound the rank of every possible auxiliary.

Write $U_i$ for the trace-zero matrices over $L$. For $T\subseteq[r]$ let $W_T$ use $U_i$ on $T$ and the scalar line elsewhere. Over $L$ the spaces $W_T$ form a direct decomposition of $M_L=M\otimes L$. They are pairwise nonisomorphic absolutely simple modules for the product of special linear groups. Indeed the adjoint module is absolutely simple by simplicity of the Lie algebra $\mathfrak{sl}_{n_i}$ in characteristic zero, and external tensor products of simple modules for the separate factors are simple. The factors acting nontrivially distinguish them. Write
\[
 w(T)=\dim_L W_T=\prod_{i\in T}(n_i^2-1).
\]

Given a return of length one, form $B:M\to A$ by $B(x)=F(x\otimes c)$. Its rational kernel is stable under the joint Zariski closure since stability of a subspace is a closed condition. Thus it is a sum of some $W_T$. In particular each $W_T$ on which $B$ is nonzero contributes its full dimension independently. This argument does not require that the auxiliary action factor through the group on $M$.

Choose any integral linear functional $\ell$ on $A$ with $\ell(c)=1$, possible by primitivity. It need not respect any group action. Fix a basis in each $V_i$ and write $E_i'$ for the first diagonal matrix unit. Consider the multilinear polynomial
\[
 f(X)=\ell B\left(\bigotimes_i (I_{n_i}-X_i n_i E_i')\right)
       =\sum_{S\subseteq[r]} a_S\prod_{i\in S}X_i.
\]
Then $a_\varnothing=p^b$ and $n_S\mid a_S$. Put $m=\min_S v_p(a_S)$, with $v_p(0)=+\infty$. Reduce $p^{-m} f$ modulo $p$ to a nonzero multilinear polynomial $\bar f$ and choose an inclusion-maximal monomial $S$ with nonzero coefficient. It satisfies $d(S)\le m\le b$.

This argument is related to finite-grid support bounds of Alon--F\"uredi and their coding-theoretic interpretation \cite{grid}. We include the short argument because the relevant weights here come from representation dimensions.

For each $U\subseteq[r]\setminus S$ set the variables outside $S$ to the indicator of $U$. The coefficient on the full monomial in $S$ stays nonzero by maximality. A nonzero multilinear polynomial cannot vanish on the whole Boolean cube over any field, since successive differences of the values recover its coefficients. Hence some $T$ with $T\setminus S=U$ has $\bar f(\mathbf1_T)\ne0$. The tensor at $\mathbf1_T$ lies in $W_T$ because $I_{n_i}-n_i E_i'$ has trace zero. It follows that
\[
 \rk A\ \ge\ \sum_{\bar f(\mathbf1_T)\ne0}w(T)
 \ \ge\ \sum_{U\subseteq[r]\setminus S}w(U)
 \ =\ \prod_{i\notin S}n_i^2 .
\]
The middle inequality uses $w(T)\ge w(U)$ for each selected extension of $U$. These choices are distinct since their intersections with $[r]\setminus S$ differ. The last sum factors as $\prod_{i\notin S}(1+(n_i^2-1))$. This proves the minimum.

\subsection{Equality and the integral boundary}
At equality $S$ minimizes the formula and each selected $T$ equals $U$, since all factors $n_i^2-1$ exceed one. There is no space for further summands. Thus $B_L$ kills precisely the summands meeting $S$ and factors through partial trace on $S$, followed by a rational isomorphism. The latter sends the remaining unit to $(p^b/n_S)c$ and may be rescaled over $L$. Partial trace is surjective over $R$ by inserting matrix units. Consequently the unscaled factor is integral, since the rational kernel condition kills the integral kernel as well. This proves Theorem~\ref{M}.

Even in the Hodge case the resulting integral map need not be onto. At $p=2$ take a single elliptic factor, $b=0$, and in $M_2(\Q)$ take $A$ with first column in $\frac12 R^2$ and second column in $R^2$. Give it the same rational Hodge structure. The identity is primitive in $A$ and left multiplication by $M_2(R)$ preserves it. The map $B$ is the inclusion of index four, although the rank is optimal for a non-CM curve.

\section{Elliptic curves and algebraic operations}\label{ec}
For the Hodge case Imai's product theorem \cite[Proposition, p.~368]{Imai} identifies the Hodge group of the product of the pairwise nonisogenous elliptic curves with the product of the individual groups. Each non-CM factor has Hodge group $\SL_2$. Indeed the connected reductive Hodge group is contained in $\SL_2$ by the polarization, and a proper such subgroup would be a torus or trivial, with centralizer larger than the scalars on $H^1$. The rational Hodge endomorphisms of $H^1$ are just the rational endomorphisms of the elliptic curve, by the description of complex tori by lattices and complex structure.

Every Hodge functional on $M$ and every rational kernel of a Hodge morphism out of $M$ is stable in the required sense under this group. In fact it is fixed or preserved by the Hodge circle and hence by its rational algebraic envelope. The proof of Theorem~\ref{M} therefore applies, with $n_i=2$. At two a minimizing $S$ has size $\min(r,b)$ and $p^b/n_S=1$ for $b\le r$. The rational isomorphism in the equality argument is a Hodge morphism because partial trace and $B$ are, and partial trace is surjective. At odd primes the full trace is affordable. This proves the numerical assertions of Theorem~\ref{K}.

For Theorem~\ref{L}, Serre's open image theorem \cite{SerreEC} for a single elliptic curve and Lombardo's explicit product theorem \cite[Theorem~1.1]{Lombardo} for at least two curves give an open image in the group of tuples with equal determinant on the Tate modules. Passing to the dual action on first cohomology preserves the special linear factors. In particular the closure contains the product of the special linear groups. Indeed a sufficiently small congruence subgroup contains the independent upper and lower one-parameter unipotents at all parameters in an open ideal. These are Zariski dense in the corresponding root subgroups, which generate each special linear group. No full image modulo two is required. Apply Theorem~\ref{M} over $\Z_p$.

\subsection{Realizing the minima by correspondences}
For an elliptic curve $E$ with origin $o$ the integral correspondence
\[
 \pi_1=\Delta_E-[o\times E]-[E\times o]
\]
acts as the identity on $H^1$ and as zero on $H^0$ and $H^2$. The diagonal acts identically. The first subtracted class integrates against the point on the first factor and returns a constant, while the second integrates the top degree and multiplies by the point on the second factor. The cup pairing on $H^1$ into the rank-one Tate twist is unimodular. It identifies the dual with $H^1$ up to the opposite twist. The diagonal restricted by $\pi_1$ gives the coevaluation tensor, namely the identity in $H^1\otimes(H^1)^\vee$. Evaluation is cup product followed by integration. These operations use diagonals, the structural morphism and their transposes, all defined over the ground field.

Composition of endomorphisms contracts the middle dual and vector. Trace closes the remaining pair. In graded cohomology interchanging two odd classes contributes a minus sign, so a categorical loop giving negative ordinary trace is multiplied by $-1$. This is an integral correction. Products, permutations and compositions of the displayed correspondences therefore realize every operation of the upper bound, including the auxiliary unit. The factors $p^b/n_S$ are allowed coefficients. Conversely every correspondence in these realizations gives a Hodge or Galois morphism, so the same lower bound holds. This completes both proofs. The equality asserted here is in the cohomological realizations. No inverse to the general cycle class map is used.

\subsection{Repeated curves and isogenies of invertible degree}
The independence assumption can be relaxed in a controlled way. Partition the list into $t$ blocks with pairwise geometrically nonisogenous non-CM representatives. Suppose each member is related to its representative by an isogeny of degree prime to $p$, defined over the base field in the Galois case. Then all formulas of Theorems~\ref{K} and~\ref{L} hold with $t$ in place of $r$ and with the representatives in the equality statement. Indeed the isogeny on first cohomology is invertible over $R$ by the dual isogeny formula. Conjugation identifies the endomorphism algebras and units integrally. Within each block ordered multiplication and insertion of units give comparison maps in both directions. These maps preserve the marked inputs, hence transport any solution on the same auxiliary. The isogenies, their scaled duals and the two operations are all realized by correspondences. This also covers arbitrary positive repetitions of each curve.

\section{A block argument and integral isogenies}\label{pairs}
The preceding argument used multiplicity one. For isogenous curves a single block can contain several copies of the same irreducible representation. The replacement for the trace-zero matrix is the common kernel of the invariant functionals.

\subsection{Support without multiplicity one}
Consider a finite list of free lattices $N_i$ with invariant primitive vectors $z_i$. Suppose the rational symmetry used to test functionals and kernels on their tensor product is a product of groups $G_i$ acting separately. More precisely every allowed functional is invariant and every kernel of a map produced by inserting the auxiliary state is stable under that product. Assume the $N_{i,L}$ are absolutely semisimple and each nontrivial simple constituent has dimension at least $w_i>1$ over an algebraic closure. Write
\[
 H_i=N_i^\vee\cap (N_{i,L}^\vee)^{G_i},\qquad
 H_i(z_i)=p^{a_i}R,\qquad
 T_i=\bigcap_{\ell\in H_i}\ker(\ell:N_{i,L}\to L),
\]
assuming each evaluation ideal is nonzero and that invariants commute with extension of the fraction field. Put $z=\bigotimes_i z_i$.

\begin{lem}\label{block}
Every allowed scalar value at $z$ is divisible by $p^{\sum_i a_i}$. Every return on this input at cost $b$ requires
\[
             \rk A\ge
              \min_{\sum_{i\in S} a_i\le b}\prod_{i\notin S}(1+w_i).
\]
If each local optimal scalar map and a cost-zero return of rank $1+w_i$ are allowed, both bounds are exact, provided the operations are closed under tensor products and integral scaling.
\end{lem}
\begin{proof}
The modules $H_i$ are saturated, hence direct summands of the free duals. Taking bases adapted to these summands shows that the integral intersection of the rational product of the invariant spaces with the dual lattice is $\bigotimes_i H_i$. This proves the scalar bound. The functional $\ell\mapsto\ell(z_i)/p^{a_i}$ on $H_i$ extends integrally to $N_i^\vee$, giving $u_i\in N_i$ such that $z_i-p^{a_i}u_i\in T_i$.

For the rank bound use the polynomial in Section~\ref{matrix} with local arguments $z_i-X_i p^{a_i}u_i$. A nonvanishing Boolean evaluation after normalized reduction, indexed by $T$, forces the image to contain a constituent on which precisely the factors indexed by $T$ act nontrivially. Indeed the rational space $T_i$ consists of the nontrivial isotypic components by semisimplicity, while $z_i$ is fixed. Pass to an algebraic closure and use the quotient by the stable kernel, so no action on the whole auxiliary is needed. Constituents with different supports cannot be isomorphic, and a constituent with support $T$ has dimension at least $\prod_{i\in T}w_i$. The same maximal monomial and extension argument gives the displayed bound. Tracing the selected blocks by their optimal scalar maps and using the unit returns on the others realizes it after adjusting the scalar by a unit and a nonnegative power of $p$.
\end{proof}

\subsection{The two-lattice calculation}
\begin{proof}[Proof of Theorem~\ref{N}]
In a block, repeated homothetic lattices can be combined by multiplication and reversed by inserting units. The rational identifications needed for this give integral Hodge or Galois isomorphisms after rescaling. To check algebraicity here and below, one may choose a primitive generator of the rank-one integral group of homomorphisms between the two isogenous curves. The generator is defined over the base field in the Galois case: each Galois element fixes a nonzero multiple of the generator and therefore the generator itself, by torsion-freeness. Its map on cohomology is primitive at $p$, since divisibility by $p$ would imply that the isogeny kills the full $p$-torsion and hence factors through multiplication by $p$. This uses the dual action on first cohomology and the identification of reduction of the Tate module with $p$-torsion, or the corresponding complex lattice description. Indeed the quotient of an elliptic curve by its full $p$-torsion is the multiplication-by-$p$ map, so such a factorization would contradict primitivity. A primitive map identifying homothetic lattices is an isomorphism locally, with inverse given by the dual isogeny divided by the degree, a unit. This also proves the equivalence of homothety and the existence of a prime-to-$p$ isogeny for a pair.

A one-class block has scalar ideal $2R$. In a two-class block choose the two lattices $V,W$ in their common rational plane. By elementary divisors, after homothety they have bases $(v_1,v_2)$ and $(v_1,p^\delta v_2)$ with $\delta>0$. In these coordinates the endomorphism lattices are
\[
 \End(V)=M_2(R),\qquad
 \End(W)=\begin{pmatrix}R&p^{-\delta}R\\p^\delta R&R\end{pmatrix}.
\]
For the diagonal special linear group, the invariant rational functionals on $\End(V)\otimes\End(W)$ are precisely
\[
              (X,Y)\longmapsto
              \alpha\,\tr(X)\tr(Y)+\beta\,\tr(XY).
\]
Indeed the scalar and adjoint summands are nonisomorphic, absolutely simple and self-dual. Taking $X=E_{11}$ and $Y=E_{22}$ forces $\alpha\in R$. Taking $X=E_{21}$ and $Y=p^{-\delta}E_{12}$ forces $\beta\in p^\delta R$. These conditions suffice by inspection of the entries. The value ideal at the pair of identities is therefore $(4,2p^\delta)R$, equal to $4R$ at two and the unit ideal otherwise. It is attained by the product trace up to a unit.

For a zero-cost return take the rank-four lattice $A=\ch_R(W,V)$, a primitive isogeny map $c:W\to V$ as above and the action
\[
                        (X,Y,Z)\longmapsto XZY.
\]
This action only composes maps with matching domains and uses no inverse of the isogeny. Its cohomological realization follows from the contractions in Section~\ref{ec}. One-class blocks use ordinary multiplication as before.

Finally Imai's theorem or the product open image theorem applied to the representatives gives independent special linear factors on the blocks. The rational action inside one block is diagonal via the given isogenies. Its nontrivial simple constituents have dimension at least three: the center acts trivially and the simple $\SL_2$-modules in characteristic zero have dimensions $m+1$ with central sign $(-1)^m$ for $m\ge0$ \cite[Lecture~11]{FH}. Lemma~\ref{block} applies with $w_i=3$. Lemma~\ref{algebra} removes the dependence on $j$. This proves the result.
\end{proof}

\section{Symplectic symmetry and the exceptional unit cost}\label{symp}
For odd $p$ the self-adjoint matrices permit a smaller carrier than all endomorphisms. At two the same formula involves division by two. To prove that this denominator matters, we use the action on all states reachable from the chosen state.

\subsection{The constituent bound and the upper constructions}
Write $X^\dagger$ for the adjoint relative to the alternating form. In characteristic zero the endomorphism module decomposes under the symplectic group as
\[
             L I_n\oplus \mathfrak s\oplus W_0,\qquad
 \mathfrak s=\{X:X^\dagger=-X\},\quad
 W_0=\{X:X^\dagger=X,\ \tr X=0\}.
\]
Here $\mathfrak s$ is the simple adjoint module of dimension $n(n+1)/2$. For $g\ge2$ the space $W_0$ is the irreducible primitive exterior square of dimension $\binom n2-1$ \cite[Lecture~17]{FH}. The perfect form identifies the two summands with the symmetric square and the primitive alternating square respectively. In particular the only invariant scalar functionals are multiples of trace, with integral multiple forced by $E_{11}$. For $g=1$ the assertion is Theorem~\ref{M}, since the symplectic group is $\SL_2$. Assume henceforth that $g\ge2$.

With $b<d$, insertion of $c$ gives a map $B$ whose rational image contains the scalar line and at least one nontrivial summand. Otherwise an integral functional on the auxiliary taking $c$ to one would compose with $B$ to give an invariant integral functional of value $p^b$, contrary to the trace ideal. Thus $\rk A\ge\binom n2$. The self-adjoint integral lattice has that rank and contains the primitive class $I_n$. The formula
\[
                (X,Z)\longmapsto \frac{p^b}{2}(XZ+ZX^\dagger)
\]
preserves it whenever $p$ is odd or $b\ge1$ and returns $p^b I_n$ at the two identities. It respects similitudes. For $b\ge d$ use scalar trace and rescale. Ordinary multiplication gives the remaining upper bound $n^2$. We prove next that at two this last bound is sharp for $b=0$.

\subsection{The subspace generated by the returned vector}
Let $D_X=F(X\otimes-)$, after reducing to length one. Inside $A_L$ take the span $A'$ of $c$ and all $D_{X_k}\cdots D_{X_1}c$ for arbitrary rational matrices. Words up to some finite length suffice by finite dimension. The map from the corresponding sum of tensor powers of $M_L$ onto $A'$ has kernel invariant under the symplectic group. For an actual group this follows by Zariski closure, and for Hodge maps by the rational envelope of the Hodge circle. Thus $A'$ inherits a symplectic action with $c$ fixed. The rule $X\otimes z\mapsto D_Xz$ on this space is equivariant, as is seen by including words one step longer: the quotient actions agree on the shorter words. The center acts trivially. For integral $X$, $D_X$ preserves $A'\cap A$, a full lattice. In particular every eigenvalue on any invariant subspace has nonnegative valuation.

We record a dimension fact. Every nontrivial simple symplectic representation with trivial central action has dimension at least $\binom n2-1$ for $g\ge2$. By the highest weight classification and Weyl dimension formula \cite[Lectures~17 and~24]{FH}, dimension is nondecreasing in each fundamental-weight coefficient, since each positive coroot is a nonnegative sum of simple coroots. A highest weight supported only at the first node must have even coefficient and is bounded below in dimension by that of the symmetric square. For a nonzero coefficient at node $k\ge2$ use the fundamental dimension
\[
 D_k=\binom{2g}k-\binom{2g}{k-2},\qquad 2\le k\le g .
\]
Cancelling factorials gives $D_k=\binom{2g+2}{k}(g+1-k)/(g+1)$. The ratios $D_{k+1}/D_k=(2g-k+2)(g-k)/((k+1)(g-k+1))$ decrease, so the minimum is at an endpoint. Now $D_2=(2g+1)(g-1)$ and $D_g=\binom{2g+2}{g+1}/(g+2)$. The latter is at least $D_2$: equality holds at $g=2,3$, and thereafter the ratio of successive values of $D_g$ as $g$ increases is $2(2g+3)/(g+3)$, larger than the corresponding ratio for $(2g+1)(g-1)$.

\subsection{Two diagonal operators}
\begin{proof}[Completion of the proof of Theorem~\ref{O}]
Suppose $p=2$, $b=0$ and $\dim A'<n^2$. Choose a symplectic basis ordered in pairs. In each pair take the diagonal matrix with entries $1,-1$, and let $H$ be their direct sum. Then $H\in\mathfrak s$ and $H\equiv I_n\pmod2$. Since $B(X)=D_Xc$ and $B(I_n)=c$ is primitive, $B(H)\equiv c\not\equiv0\bmod 2A$. Hence $A'$ contains an adjoint summand. The remaining dimension after this summand and the fixed line is strictly less than $\binom n2-1$. The dimension fact and semisimplicity imply that $A'=T\oplus\mathfrak s$ with $T$ entirely trivial and $c\in T$. We identify the adjoint copy by an equivariant isomorphism. The argument may also be carried out after extending scalars to a splitting field.

For each $i$ let $X_i$ project onto the first vector of the $i$-th pair, and let $H_i$ have diagonal entries $1,-1$ on this pair and zero elsewhere. The diagonal torus fixes exactly
\[
                          T\oplus\bigoplus_{j=1}^g L H_j
\]
in $A'$. Each $D_{X_i}$ preserves this space. Its restriction there has the form
\[
 \begin{split}
 D_{X_i}(t)&=U t+\ell(t)H_i,\qquad t\in T,\\
 D_{X_i}(H_i)&=v+\alpha H_i,\qquad
 D_{X_i}(H_j)=\gamma H_j \quad(j\ne i),
 \end{split}
\]
with the same $U,\ell,v,\alpha,\gamma$ for every $i$. Indeed the symplectic swaps of the two basis vectors up to sign in every pair $j\ne i$ fix $X_i$ and negate only $H_j$ on this subspace. Permuting pairs gives the remaining equalities. The $T$-component on $T$ for each projection onto a second vector is also $U$ by the swap in its own pair. Summing the $2g$ projections and using $D_{I_n}c=c$ gives $Uc=c/(2g)$.

The eigenvalue $\gamma$ is integral, since each $D_{X_i}$ preserves $A\cap A^\prime$ and $g\ge2$ supplies an eigenvector $H_j$ with $j\ne i$. Moreover $(D_{X_1}+D_{X_2})(H_1-H_2)=(\alpha+\gamma)(H_1-H_2)$, so $\alpha$ is integral as well. For $i=1,2$ subtract $\gamma$ times the identity operator from $D_{X_i}$ to obtain $P_i$. These preserve the scalar extension of $A\cap A^\prime$ to the valuation ring because both summands preserve that lattice. Each kills the $H_j$ for $j\ne i$, and its image on the torus-fixed space is contained in $T\oplus L H_i$. Consequently $P_1P_2$ on $T\oplus L H_1$ has block form
\[
               \begin{pmatrix}(U-\gamma I_T)^2&0\\ *&0\end{pmatrix}.
\]
It has eigenvalue $(1/(2g)-\gamma)^2$ of negative valuation, a contradiction. This proves the missing lower bound and completes Theorem~\ref{O}.
\end{proof}

The last argument needs only the integrality of $\gamma$ and the presence of two distinct pairs. For independent symplectic blocks at odd primes with $n_i=2g_i\ge4$, Lemma~\ref{block} and the self-adjoint construction also give
\[
 \rho_j(b)=\min_{\sum_{i\in S}v_p(n_i)\le b}
                  \prod_{i\notin S}\binom{n_i}{2}.
\]
This product assertion assumes independent full symplectic groups on the inputs and that the displayed maps are permitted in the realization. It does not assert such independence for arbitrary abelian varieties.

\section{Consequences for the integral Hodge quotient}
Let $p=2$ and $r\ge1$. The functional $M^\vee\to R$ given by evaluation at $y$ is a surjection of underlying modules since $y$ is primitive. It admits no integral Hodge section, since a section would give an element of $M^\vee$ of Hodge type $(0,0)$ taking value one. Even after taking any positive tensor power this remains impossible. Nevertheless
\[
 \inf_{j\ge1}\frac{v_2(J_j(y))}{j}=0,\qquad \rho_1(0)=4^r .
\]
Thus an integral Hodge quotient can have no section on any power and still attain the integral endpoint of Theorem~\ref{general} by return. The auxiliary rank is unbounded in this family. The effect occurs already for a single site, so the relevant size is the rank of its carrier rather than an entanglement measure.

For comparison, replace $M$ by the split lattice $R\oplus\ker(\tr_{\rm all})$ with state $(1,0)$, where $\tr_{\rm all}$ is the product trace. Over the fraction field the map $(t,z)\mapsto ty+z$ is a marked isomorphism. On the split lattice the cost-zero rank is one. This example identifies the additional information needed to transport exact restrictions through a scalar-extended equivalence such as \cite{ATC}. Neither the example nor the proofs require that equivalence.

\section{Limitations and open problems}
\subsection*{The geometric question}

The paired lift uses the square of a divisor and the projection to one line. It supplies no third divided power of a perfect cross divisor. By \cite[Corollary~9.2 and Theorem~10.3]{base}, the existence of such an algebraic divided cube is equivalent to the full integral Hodge assertion on $J^2$ and to algebraicity of the first cohomological projector of $S$. These remain open. In particular Corollary~\ref{defect} is a statement about the cokernel of a restriction map, and its exponent need not be attained by the defect of any individual Hodge class.

Theorem~\ref{allD} supplies every denominator greater than one. Denominator one occurs even for a nonsplit quotient: use $B_0=\Q X_0\oplus U_1$ with basis $h,e,e'$ at $a=1$ in the construction. The constant functional sending $X_0,e,e'$ to $1,-p,0$ is divisible by $p$ on the lattice and agrees with $q^{\otimes n}$ after taking the $n$-th power and restricting to total index zero. The tensor $(pX_0)^{\otimes n}$ attains the resulting cost $n$. Which denominators occur when the Hodge types are fixed? Lemma~\ref{algebra} and Theorem~\ref{K} exhibit integral slopes attained by return even though all finite direct extraction costs per copy are larger. A general criterion remains open.

\subsection*{Permutation lattices}

Which finite groups admit the integral formula for every subgroup and multiplier? For general $p$-groups must an optimal state lattice for the regular input be a transitive permutation module? The cyclic and elementary abelian arguments use different character constraints.

\subsection*{Elliptic and symplectic factors}

Which other nonsplit Hodge quotients admit an exact return at the rounded limiting cost? For three or more distinct lattice classes within one isogeny block, can the relative positions of the lattices determine both the scalar ideal and the smallest carrier? For products of symplectic blocks at two, how do the intermediate costs combine? These calculations do not decide the algebraicity of arbitrary integral Hodge or Tate classes.

\section{Code and reproducibility}
The accompanying \path{code/} directory contains the scripts and archived outputs for the two checks below. They illustrate the proofs and supply no mathematical premise.
\subsection*{Projective incidence and return}

The auxiliary check \texttt{flat\_gpu.py} enumerates sets of projective points of sizes $s-1,s$ with $s=(p^k-1)/(p-1)$ in the elementary abelian proof. It unpacks a combination index, then counts avoiding subspaces. The columns below record the total over both sizes and the number meeting all the subspaces at size $s$. At size $s-1$ all six counts are zero.
\begin{center}
\begin{tabular}{rrr rr}\toprule
$p$&$a$&$k$&Sets tested&Meeting all\\\midrule
2&4&3&11,440&15\\
3&3&2&1,001&13\\
2&5&2&4,960&155\\
5&3&2&906,192&31\\
2&5&3&3,365,856&155\\
2&5&4&565,722,720&31\\\bottomrule
\end{tabular}
\end{center}
The run used an NVIDIA GeForce RTX 3050 Laptop GPU with NVRTC 12.9. The file \texttt{incidence.jsonl} records histograms and kernel hashes. The script \texttt{check.py} checks the totals and the first two factorial moments by counting incidences, replays the small histograms in full and tests 11,175 integral norm lifts. These computations are independent of the proofs. The driver layer adapts \cite{code}.

The accompanying \path{code/check_specializations.py} also lifts
all 176 two-by-two involutions, including the identity, modulo eight
to solutions modulo $2^{18}$ by the update in Lemma~\ref{lift}. It
checks the permutation construction of Theorem~\ref{J} for all nine
primes from five through thirty-one. The record is
\path{code/specializations.txt}. These tests concern the construction
and the correction step only.

\subsection*{Weighted support}

The weighted support step permits a finite check independent of the geometry. For five rank-two factors we evaluated every nonzero multilinear polynomial over $\mathbb F_2$ of degree at most three. For exact degree $b$ the proof gives the support bound $4^{5-b}$, counting a point indexed by $T$ with weight $3^{|T|}$. Equality forces the support to be precisely the sets disjoint from a fixed $b$-set, by the equality argument above. Conversely the indicator polynomial $\prod_{i\in S}(1-X_i)$ attains that bound when $|S|=b$.

\begin{center}
\begin{tabular}{rrrrr}\toprule
Degree & Polynomials & Lower bound & Below & Equal\\\midrule
0 & 1 & 1024 & 0 & 1\\
1 & 62 & 256 & 0 & 5\\
2 & 65,472 & 64 & 0 & 10\\
3 & 67,043,328 & 16 & 0 & 10\\\bottomrule
\end{tabular}
\end{center}
The script \texttt{boolean\_gpu.py} uses the driver loader in \texttt{flat\_gpu.py}, adapted from \cite{code}, to combine bit masks of monomial evaluations by exclusive or. The recorded run in \texttt{boolean.json} used an NVIDIA GeForce RTX 3050 Laptop GPU and NVRTC 12.9. The script \texttt{check.py} checks the kernel hash, the counts by degree and the predicted equality counts. It independently recomputes degrees at most two by the subset transform. None of these counts enters the proof.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908745}{10.5281/zenodo.25908745}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The CPU tests include comparisons with archived GPU data. The arguments are presented for independent review. No formal verification is claimed.


\begin{thebibliography}{99}
\bibitem{base} S. Pineda Montoya, Integral Hodge classes and the exact section ideal of an Albanese surface with an order-nine symmetry, \href{https://hexagonmath.org/2612.13614v1}{HexagonMath 2612.13614v1} (2026).
\bibitem{catg} S. Pineda Montoya, Categorical arithmetic tensor geometry: graded spectra and reconstruction of symmetry, \href{https://hexagonmath.org/2612.13600v1}{HexagonMath 2612.13600v1} (2026).
\bibitem{cyclo} S. Pineda Montoya, Integral Tate classes, cyclotomic descent and the obstruction on powers of a supersingular fourfold, \href{https://hexagonmath.org/2612.13607v1}{HexagonMath 2612.13607v1} (2026).
\bibitem{dfly} R. Duan, Y. Feng, X. Li and M. Ying, Multiple-copy entanglement transformation and entanglement catalysis, \emph{Phys. Rev. A} \textbf{71} (2005), 042319. \href{https://doi.org/10.1103/PhysRevA.71.042319}{doi:10.1103/PhysRevA.71.042319}.
\bibitem{chen} L. Chen, E. Chitambar, R. Duan, Z. Ji and A. Winter, Tensor rank and stochastic entanglement catalysis for multipartite pure states, \emph{Phys. Rev. Lett.} \textbf{105} (2010), 200501. \href{https://arxiv.org/abs/1003.3059}{arXiv:1003.3059}.
\bibitem{returns} S. Pineda Montoya, Symmetries, conversion rates and exact catalysts, \href{https://hexagonmath.org/2612.13613v1}{HexagonMath 2612.13613v1} (2026).
\bibitem{mixed} C. Haase, M. Juhnke-Kubitzke, R. Sanyal and T. Theobald, \href{https://www.math.uni-frankfurt.de/~theobald/publications/mixedehrhart1.pdf}{Mixed Ehrhart polynomials}, Theorem 2.1.
\bibitem{Higman} M. Brou\'e, \href{https://webusers.imj-prg.fr/~michel.broue/Higman.pdf}{Higman criterion revisited}, discussion of relative projectivity and relative traces.
\bibitem{BB} R. C. Bose and R. C. Burton, \href{https://doi.org/10.1016/S0021-9800(66)80007-8}{A characterization of flat spaces in a finite geometry and the uniqueness of the Hamming and the MacDonald codes}, J. Combin. Theory 1 (1966), 96--104.
\bibitem{Imai} H. Imai, \href{https://doi.org/10.2996/kmj/1138847263}{On the Hodge groups of some abelian varieties}, K\^odai Math. Sem. Rep. 27 (1976), 367--372.
\bibitem{SerreEC} J.-P. Serre, Propri\'et\'es galoisiennes des points d'ordre fini des courbes elliptiques, Invent. Math. 15 (1972), 259--331.
\bibitem{Lombardo} D. Lombardo, An explicit open image theorem for products of elliptic curves, \ax{1501.04600}.
\bibitem{FH} W. Fulton and J. Harris, \emph{Representation Theory: A First Course}, Graduate Texts in Mathematics 129, Springer (1991), Lectures 11, 17 and 24.
\bibitem{Serre} J.-P. Serre, \emph{Linear Representations of Finite Groups}, Springer, 1977, Chapters 2 and 6.
\bibitem{Maranda} J.-M. Maranda, \href{https://doi.org/10.4153/CJM-1953-040-2}{On $p$-adic integral representations of finite groups}, Canadian Journal of Mathematics \textbf{5} (1953), 344--355.
\bibitem{ATC} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/XIII/README.md}{Mixed reciprocity and the Bloch--Kato conjecture}, The arithmetic tensor curve, Paper XIII, preprint (2026).
\bibitem{grid} A. Bishnoi, P. L. Clark, A. Potukuchi and J. R. Schmitt, \href{https://doi.org/10.1016/j.endm.2016.09.011}{On the Alon--F\"uredi bound}, Electron. Notes Discrete Math. (2016).
\bibitem{code} S. Pineda Montoya, \href{https://doi.org/10.5281/zenodo.25852265}{Computational material for categorical arithmetic tensor geometry}, Zenodo (2026), CC BY 4.0.
\bibitem{archive} S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{Integral multipliers and exact return on Albanese powers, permutation lattices and matrix algebras}, preprint and reproducibility supplement,
Zenodo (2027), \href{https://doi.org/10.5281/zenodo.25908745}{10.5281/zenodo.25908745}.
\end{thebibliography}
\end{document}